\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.6cm]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[space]{cite}
\usepackage{xcolor}
\definecolor{citeblue}{rgb}{0.10,0.20,0.50}
\usepackage[colorlinks,linkcolor=black,citecolor=citeblue,urlcolor=black]{hyperref}
\usepackage{xurl}
\usepackage{etoolbox}
\usepackage{needspace}

\numberwithin{equation}{section}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{corollary}[equation]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}

\patchcmd{\thebibliography}{\sloppy}{\setlength{\itemsep}{0.5pt plus 1pt}\raggedright\sloppy}{}{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tikz}
\usetikzlibrary{calc}
\makeatletter
\g@addto@macro\@adjustvertspacing{\abovedisplayskip 9pt plus 3pt minus 4pt\belowdisplayskip\abovedisplayskip\abovedisplayshortskip 3pt plus 2pt\belowdisplayshortskip 6pt plus 3pt minus 3pt}
\def\section{\@startsection{section}{1}\z@{1.2\linespacing\@plus.7\linespacing}{.7\linespacing}{\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}\z@{.8\linespacing\@plus.5\linespacing}{-.5em}{\normalfont\bfseries}}
\def\thm@space@setup{\thm@preskip=8pt plus 3pt minus 2pt\thm@postskip=\thm@preskip}

\makeatother
\newcommand{\pur}{O}
\newcommand{\V}{V}
\newcommand{\HEC}{\mathrm{HEC}}
\newcommand{\cube}[1]{\{0,1\}^{#1}}
\newcommand{\word}{\omega}
\newcommand{\cor}{\kappa}
\newcommand{\trp}[1]{#1^{\triangle}}
\newcommand{\bij}[2]{b_{#1#2}}
\newcommand{\sbp}[1]{#1^{\mathrm{sb}}}
\newcommand{\MI}[2]{I(#1{:}#2)}
\newcommand{\Dem}{\mathcal D}
\newcommand{\Reg}{\mathcal R}
\newcommand{\Mac}{\mathcal M}
\newcommand{\ones}[1]{|#1|}
\newcommand{\up}[1]{\top_{#1}}
\newcommand{\lo}[1]{\bot_{#1}}
\newcommand{\obar}[1]{\overline{#1}}
\newcommand{\st}[1]{\mathsf{#1}}
\newcommand{\tabcap}{\vspace{7pt}}
\newcommand{\repourl}{https://github.com/ahippelainen/holographic-complexity-public}
\title[On the computational complexity of deciding holographic entropy inequalities]{On the computational complexity of deciding\\ holographic entropy inequalities}
\author[On the computational complexity of deciding holographic entropy inequalities]{Antti Hippel\"ainen}
\date{December 2026}
\hypersetup{pdftitle={On the computational complexity of deciding holographic entropy inequalities},pdfauthor={Antti Hippel\"ainen}}

\begin{document}

\begin{abstract}
We ask when it is hard to check whether a linear inequality between the entanglement entropies of boundary regions holds for all holographic states. The answer lies in how the regions on the right-hand side of the inequality cross, that is, overlap without one containing the other. If no three of them cross pairwise, it is known that Bell pairs are a sufficient test, and the check is fast. We show that for every way in which three regions can cross pairwise there are false inequalities that only geometries of exponential size violate. We also show that no algorithm decides in polynomial time whether an inequality, given as the list of its terms, is valid. The reason is that such an inequality can carry a program. The pieces into which minimal surfaces cut the bulk play the role of the configurations of a machine, and the inequality is false exactly when the machine reaches its end.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Suppose that somebody hands us a linear inequality between the entanglement entropies of several boundary regions, and that we want to know whether it holds for every holographic state. For some inequalities a short computation answers the question. For others we may search for a geometry that violates the inequality, or for a proof, and either search can take very long. In this paper we ask which inequalities are easy to check and which are hard.

Such inequalities exist because the entropies have a geometric origin. For a static state and to leading order in Newton's constant $G_N$, the entropy of a region is the area of the minimal surface in the bulk that is homologous to the region~\cite{Headrick:2007km}, divided by $4G_N$. This is the formula of Ryu and Takayanagi~\cite{Ryu:2006bv,Ryu:2006ef}. For a given state the minimal surfaces of all regions lie in the same geometry, and so the entropies of different regions constrain each other. They satisfy inequalities such as the monogamy of mutual information~\cite{Hayden:2011ag}. Every such inequality is a necessary condition for a static state to have a smooth holographic dual~\cite{Bao:2015bfa}, but before we can use it as a test we have to know that it is true. We consider static states throughout, with all regions at the same time. For regions at unequal times some of these inequalities can fail, as is reported in~\cite{Ennoura:2026rbn}.

To find out whether an inequality is true, we can replace a geometry by a weighted graph~\cite{Bao:2015bfa}. The \emph{boundary vertices} of the graph stand for the $N$ boundary regions, called parties, and for the purifier $\pur$, the rest of the boundary. The \emph{bulk vertices} stand for pieces of the bulk, and the weight of an edge is the area of the surface between two pieces. We measure the size of a geometry by the number of these pieces. In such a \emph{graph model} the entropy of a set of parties is the least total weight of edges that must be cut to separate the set from all other boundary vertices. It was shown in~\cite{Bao:2015bfa} that graph models and geometries give the same entropies, and that the possible entropies of $N$ parties form a polyhedral cone, the holographic entropy cone $\HEC_N$. A linear inequality between entropies is \emph{valid} if it holds on all graph models, and \emph{false} if it fails on at least one.

It is natural to test an inequality first on the smallest graph models, the \emph{Bell pairs}, in which a single edge joins two boundary vertices and all other boundary vertices are isolated. But this test can miss a violation. The following example will accompany us through the paper:
\begin{equation}\label{eq:Q5}
Q_5:\qquad A+B+C+D+E+ABCDE+ABC\ \ge\ ADE+ACD+ABE\ ,
\end{equation}
where a set of parties stands for its entropy, and $ABCDE$ is the entropy of the purifier. This inequality holds on all Bell pairs, and even on every graph model with a single bulk vertex, as we will see in Section~\ref{sec:demands}. Nevertheless it is false. On the graph model of Figure~\ref{fig:example}, which appears in~\cite[Appendix~A.2]{Headrick:2020gyq} and in which all edges have weight $1$, each of the seven terms on the left is separated by cutting one edge, whereas each of the three terms on the right requires three cuts. So the inequality fails there by $7<9$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.6pt},bw/.style={circle,draw,thick,fill=white,inner sep=2.2pt},ct/.style={citeblue,line width=1.5pt}]
\coordinate (v) at (-0.95,0); \coordinate (u) at (0.95,0);
\foreach \l/\a in {A/90,B/150,C/210} {\draw (v)--++(\a:1.05) node[pt] {} node[shift={(\a:0.32)}] {$\l$};}
\foreach \l/\a in {D/90,E/30,\pur/-30} {\draw (u)--++(\a:1.05) node[pt] {} node[shift={(\a:0.32)}] {$\l$};}
\draw[thick] (v)--(u);
\draw[ct] ($(v)+(210:0.55)+(120:0.22)$)--($(v)+(210:0.55)+(120:-0.22)$); \draw[ct] (0,-0.22)--(0,0.22); \draw[ct] ($(u)+(30:0.55)+(120:0.22)$)--($(u)+(30:0.55)+(120:-0.22)$);
\node[bw] at (v) {}; \node[below=4pt] at (v) {$z_1$};
\node[bw] at (u) {}; \node[below=4pt] at (u) {$z_2$};
\end{tikzpicture}
\caption{A graph model on which $Q_5$ fails. It has two bulk vertices, $z_1$ and $z_2$, and all weights are $1$. The blue marks show a minimal cut for $ABE$.}\label{fig:example}
\end{figure}

What hides the violation from the Bell pairs is the relative position of the terms on the right-hand side (RHS). A set of parties has the same entropy as its complement, which consists of the other parties and the purifier, so a term of an inequality is a split of the boundary into two parts. We say that two terms \emph{cross} if each part of one split meets each part of the other. For two sets of parties this means that they share a party and neither contains the other. The three terms on the right of~\eqref{eq:Q5} cross pairwise. The sets $ACD$ and $ABE$, for example, share $A$, while $C$ lies only in the first and $B$ only in the second. One case is known to be easy. If no three RHS terms of an inequality cross pairwise, it is valid as soon as it holds on all Bell pairs, as is derived in~\cite{Canli_2026} from a theorem of Karzanov and Lomonosov on flows in graphs.

Three RHS terms that cross pairwise are common, as was noted in~\cite{Headrick:2020gyq}. For example, of the $1877$ inequalities listed for six parties in~\cite{Hernandez-Cuenca:2023iqh}, all but six have them. We want to know what happens for each way in which terms can cross, so we first have to say what such a way is. In Figure~\ref{fig:pattern}(a) the five parties $A,B,C,D,E$ of $Q_5$ and the purifier $\pur$ stand at six points, and each of the three RHS terms is a line that splits the points into two parts. We now keep the points and the lines and place other parties at the points. In Figure~\ref{fig:pattern}(b) two parties $F$ and $G$ stand where $A$ was. The same three lines then give the terms $FGDE$, $FGCD$ and $FGBE$ of an inequality on six parties, and these terms cross in the same way as before.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.6pt},ln/.style={citeblue,thick}]
\foreach \dx/\nm/\a/\fa in {0/(a)/A/A,7.4/(b)/{F,G}/FG} {
\begin{scope}[shift={(\dx,0)}]
\foreach \t/\l in {90/\pur,30/B,-30/E,-150/D,150/C} {\node[pt] at (\t:1.15) {}; \node at (\t:1.48) {$\l$};}
\node[pt] at (-90:1.15) {}; \node at (-90:1.5) {$\a$};
\draw[ln] (180:1.75)--(0:1.75) node[right,font=\small] {$\fa DE\,|\,BC\pur$};
\draw[ln] (120:1.75)--(-60:1.75) node[below right=-3pt,font=\small] {$\fa CD\,|\,BE\pur$};
\draw[ln] (-120:1.75)--(60:1.75) node[above right=-3pt,font=\small] {$\fa BE\,|\,CD\pur$};
\node at (-2.3,1.55) {\nm};
\end{scope}}
\end{tikzpicture}
\caption{(a) The RHS terms of $Q_5$ as three splits of six points. Each line separates the points into two sets of three. (b) The same pattern with two parties $F$ and $G$ in the place of $A$.}\label{fig:pattern}
\end{figure}

In general, a \emph{pattern} is a family $\mathcal F$ of splits of a finite set of points into two nonempty parts, such as the three lines in the figure. To obtain an inequality with this pattern we place the parties and the purifier at the points. A point may receive several of them or none. Each split of the points then gives a term, namely the set of the parties on the side where the purifier does not stand, unless all of them stand on the same side as the purifier. An inequality \emph{has the pattern} $\mathcal F$ if for some placement each of its RHS terms is given in this way by a member of $\mathcal F$. Its left-hand side (LHS), its coefficients and its number of parties are arbitrary. For example, every inequality of the form
\begin{equation*}
\text{LHS}\ \ge\ \beta_1\,ADE+\beta_2\,ACD+\beta_3\,ABE
\end{equation*}
with positive coefficients $\beta_r$ has the pattern of Figure~\ref{fig:pattern}, whatever terms stand on the left.

To say what is hard we need a few notions from complexity theory. By an algorithm we mean a deterministic one, which uses no random numbers. It runs in \emph{polynomial time} if the number of its steps is bounded by a polynomial in the length of the input. A decision problem is a question with the answer yes or no. The class EXPTIME consists of the decision problems that an algorithm solves in exponential time, that is, in a time bounded by $2$ to the power of such a polynomial. A problem is \emph{EXPTIME-complete} if it lies in this class and every problem of the class can be translated into it in polynomial time, without changing the answer. In this paper we give a proof of the following statement.

\needspace{6\baselineskip}
\begin{theorem}\label{thm:main}
Fix a family $\mathcal F$ of splits of a finite set of points.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If no three splits in $\mathcal F$ cross pairwise, then an inequality with the pattern $\mathcal F$ is valid if and only if it holds on all Bell pairs. This is checked in polynomial time from the list of its terms.
\item If three or more splits in $\mathcal F$ cross pairwise, then the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $n\ge1$ there is an explicit inequality with the pattern $\mathcal F$ on at most $8n+9$ parties, with three RHS terms, that is false and holds on every graph model with fewer than $2^n$ bulk vertices.
\item Deciding whether an inequality with the pattern $\mathcal F$ is valid, when it is given as the list of its terms with their coefficients, is EXPTIME-complete. This is so already for inequalities with three RHS terms.
\end{enumerate}
\end{enumerate}
\end{theorem}

What does the theorem mean for somebody who tests inequalities? As long as no three RHS terms cross pairwise, the Bell pairs are a complete test. As soon as three of them do, an inequality can be false and still hold on every graph of a size polynomial in $N$, and no algorithm is fast on all such inequalities. In the worst case the time that is needed grows exponentially with the number of parties. For some constant $c>0$ no algorithm decides in time $2^{cN}$ the validity of all inequalities on $N$ parties, even if their number of terms and their coefficients are bounded by a polynomial in $N$ (Corollary~\ref{cor:time}). Many statements of this kind have to assume that the classes P and NP are different. Here nothing has to be assumed, because some problems in EXPTIME are known to require exponential time~\cite{Hartmanis_1965} (see e.g.~\cite{Allender_1998}), and each of them can be translated in polynomial time into the question whether an inequality is valid.

The inequalities that one meets in practice may well be easier. The time is measured against the length of the input, and so it depends on how an inequality is handed to us. We take the list of its terms with their coefficients. This is the form in which inequalities are usually written, and it is also the input in~\cite{Hannula_2024}, where validity over other classes of set functions is studied. One can instead write down a coefficient for each of the $2^N-1$ entropies, and for our inequalities most of these coefficients are zero. This input is exponentially long, and an algorithm that is fast compared with it may still take a time exponential in $N$. For this input the question was asked in~\cite{Avis:2021xnz}, and the theorem gives no answer to it.

An exponential size of the graphs may seem natural, since $N$ parties have $2^N-1$ entropies. But the inequalities of part~(i) contain only polynomially many of them, and one could expect that a false inequality with so few terms already fails on a small graph. The idea behind the theorem is that such an inequality can carry a program. In a proof by contraction~\cite{Bao:2015bfa} the bulk is cut along the minimal surfaces of the LHS, and each piece is labeled by a string of bits, which records on which side of each surface the piece lies. The memory of a computer is a string of bits as well. We will construct inequalities for which these strings can be read as the \emph{configurations} of a machine, each of which consists of a state of the machine and the content of its memory. Such an inequality is false exactly when the machine can get from its start to its end. In the simplest case the run of the machine is itself the violating geometry, with one piece of the bulk for each configuration on the way. A machine with few states can run for a very long time. So a short inequality can need a very large geometry to violate it, and since every computation that takes exponential time can be encoded in this way, a fast method to decide validity would predict the outcome of all of them.

An example shows how much a test on small graphs can miss. In Section~\ref{sec:machines} we construct a family of inequalities on $45$ parties. Its members differ in a single number, the coefficient $\alpha$ with which the entropy of one particular party enters on the LHS. A larger $\alpha$ makes the LHS larger and the inequality easier to satisfy. The inequality is valid for $\alpha\ge663$ and false for every $\alpha<663$. For $\alpha=662$ it is therefore false, and nevertheless it holds on every graph model with fewer than $3583$ bulk vertices. A search through all these graphs would lead us to believe that $662$ is enough. On the violating graph that we construct, this party has the entropy $1$, and the two sides are $4\,752\,383$ and $4\,752\,384$. With $\alpha=663$ they would be equal. Our statements concern the entropies at leading order in $G_N$, and in a holographic state the corrections of higher order can hide so small a violation.

What was known about the size of graphs concerns mostly the cone as a whole. A number of vertices that suffices for every vector of $\HEC_N$ is given in~\cite{Bao:2015bfa} and a smaller one in~\cite{Avis:2021xnz}, and both grow doubly exponentially with $N$. From below, a dimension count of~\cite{Khan_2014} shows that some vectors need at least $2^{N/2}$ vertices, boundary vertices included (see also~\cite{Krauthgamer_2013}). But a general vector is a sum of vectors on several extreme rays, the edges of the cone. For single rays a linear lower bound on the number of bulk vertices follows from the work~\cite{Lin_2026}, which gives extreme rays on $5k+1$ parties for which every graph model contains $k$ disjoint cycles. From our inequalities we obtain rays that need exponentially many bulk vertices (Corollary~\ref{cor:rays}). As to complexity, it is decidable whether a vector lies in the cone~\cite{Aaronson:2022iyo}, and the search for proofs by contraction is discussed in~\cite{Bao:2015bfa,Hippelainen:2026paper3}. An algorithm for this search, with an estimate of its running time, is given in~\cite{Bao:2024obe}. For the entropies of arbitrary random variables the works~\cite{ChenR_2026,Konstantinidis_2026,Cha_2026} state that validity is undecidable. In each of them an inequality encodes the run of a machine, and we use the same idea for holographic entropies.

We prove part~(a) of Theorem~\ref{thm:main} in Section~\ref{sec:three}, where we also learn to design inequalities by choosing a list of simple demands. In Section~\ref{sec:machines} the demands describe a machine with a very long run. In Section~\ref{sec:gates} we let one run of a machine wait for another, which is enough to simulate every computation that takes exponential time. In Section~\ref{sec:pattern} we move the inequalities into every pattern in which three splits cross pairwise, and this proves part~(b).

\subsection*{Use of large language models and status of the proofs}
This paper was produced by large language models, instances of the Claude models of Anthropic running as autonomous agents, in November and December 2026. They found the constructions, wrote the proofs and the programs, ran the computations and wrote the text. The arguments were checked only by other instances of the same models, acting as referees and recomputing the numbers with programs of their own. Such checks may share the blind spots of the models that wrote the proofs. The author has read the paper, has checked that the references lead to the cited works, and follows its main line. However, the author has not checked the proofs in detail, and the statements attributed to the cited works were checked only by the models: each statement was matched to a verbatim passage of the cited work, and another instance of the model ruled on whether the passage supports the sentence. The earlier preprints of this series, among them~\cite{Hippelainen:2026paper3}, were produced and checked in the same way.

\subsection*{Computations and code availability}
The proofs of this paper use no computation. Programs that recompute the examples, evaluate the inequalities of Section~\ref{sec:machines} on their violating graphs for $n\le10$, and test the theorems on small machines in exact arithmetic are available under the MIT license at \url{\repourl}. The count of six-party inequalities above uses the list that accompanies~\cite{Hernandez-Cuenca:2023iqh}.

\subsection*{Conventions}
The parties are $1,\dots,N$ or $A,B,C,\dots$, and $\V$ is the set of the parties and the purifier $\pur$. The members of $\V$ are called \emph{elements}. In inequalities a set such as $ABC$ stands for its entropy $S(ABC)$, and a set that contains $\pur$ has the entropy of the complementary set of parties. We write $[P]$ for $1$ if the statement $P$ holds and for $0$ otherwise, $x_+=\max(x,0)$, and $\|\cdot\|_1$ for the sum of the absolute values of the coordinates. Names of states of machines are set in sans-serif type.

\section{Three terms on the right-hand side}\label{sec:three}

\subsection{Bell pairs}\label{sec:bell}

We begin with part~(a) of Theorem~\ref{thm:main}. Why should Bell pairs be enough when no three RHS terms cross pairwise? A flow in a graph consists of paths between boundary vertices, and the idea is to exchange each path for a Bell pair between its two ends.

We first fix the definitions, which are those of~\cite{Hippelainen:2026paper3}, except that here each element has a single boundary vertex. A \emph{graph model} $G$ is a finite graph with nonnegative edge weights and one boundary vertex for each element of $\V$. For $X\subseteq\V$, an \emph{$X$-cut} is a set of vertices that contains the boundary vertices of the elements of $X$ and no other boundary vertex. The weight of a set of vertices is the total weight of the edges with exactly one end in it. The entropy $S_G(X)$ is the least weight of an $X$-cut, and an $X$-cut of this weight is called \emph{minimal}. A set and its complement have the same entropy, so a term $S(X)$ is a split of $\V$ into two parts, and we name the split by either part. An entropy inequality is written
\begin{equation}\label{eq:Q}
Q:\qquad\sum_l\alpha_lS(I_l)\ \ge\ \sum_r\beta_rS(J_r)\ ,
\end{equation}
with positive rational coefficients. Its value $Q\cdot S_G$ on a graph model is the LHS minus the RHS. On the Bell pair of two elements $i$ and $i'$ with an edge of weight $1$, a term has the entropy $1$ if it separates $i$ from $i'$ and $0$ otherwise. The value of $Q$ there is its \emph{Bell value}
\begin{equation}\label{eq:bell}
\bij i{i'}=\sum_l\alpha_l[I_l\text{ separates }i,i']-\sum_r\beta_r[J_r\text{ separates }i,i']\ .
\end{equation}
For $Q_5$ the elements $A$ and $D$ are separated by the three LHS terms $A$, $D$ and $ABC$ and by the RHS term $ABE$, so their Bell value is $2$. The elements $A$ and $\pur$ are separated by the LHS terms $A$, $ABCDE$ and $ABC$ and by all three RHS terms, so their Bell value is $0$. In the same way we find the value $2$ for the six pairs $AD$, $AE$, $BE$, $B\pur$, $CD$, $C\pur$ and the value $0$ for the other nine. So $Q_5$ holds on all Bell pairs.

A \emph{multiflow} in $G$ is a finite family of paths between boundary vertices, each with a positive weight, such that the total weight of the paths through an edge is at most the weight of the edge. Let $\mu_{ii'}$ be the total weight of its paths between $i$ and $i'$. Every path with exactly one end in $X$ leaves every $X$-cut, so
\begin{equation}\label{eq:flow}
\sum_{\{i,i'\}}\mu_{ii'}[X\text{ separates }i,i']\ \le\ S_G(X)\ .
\end{equation}
The multiflow \emph{locks} $X$ if this is an equality. Figure~\ref{fig:flows}(a) shows an example on the graph of Figure~\ref{fig:example}: three paths of weight $1$, from $C$ to $E$, from $A$ to $B$ and from $D$ to $\pur$. Each of the three paths has exactly one end in $ADE$, so they carry the weight $3=S(ADE)$ out of this set, and the multiflow locks $ADE$. In the same way it locks $ACD$. But only the path from $C$ to $E$ has exactly one end in $ABE$, and so $ABE$ is not locked. By the locking theorem of Karzanov and Lomonosov (see~\cite{Hirai_2010}) every graph model has, for every family of sets no three of which cross pairwise, a single multiflow that locks all of them. That the locking theorem can prove an entropy inequality on graphs was pointed out in~\cite{Cui:2018dyq}, and the role of three terms that cross pairwise is discussed in~\cite{Headrick:2020gyq}.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(a)}]
We follow~\cite{Canli_2026}. For integer coefficients the statement also follows from a theorem in the library~\cite{Martin_2026}, which is written for the proof assistant Lean. The case in which no two RHS terms cross is proved in~\cite{Chen_2023} without the locking theorem. A valid inequality holds on all Bell pairs. For the converse, let all Bell values of $Q$ be nonnegative, and choose for each RHS term a split in $\mathcal F$ that gives it. If two terms cross, each part of one meets each part of the other in some element, and the point at which this element is placed lies in the corresponding parts of the two splits. So the two splits cross as well. Hence no three RHS terms cross pairwise, and in every graph model $G$ some multiflow locks all of them. For this multiflow~\eqref{eq:flow} is an equality for each $J_r$ and an inequality for each $I_l$. Multiplying by the coefficients and subtracting, we obtain
\begin{equation*}
Q\cdot S_G\ \ge\ \sum_{\{i,i'\}}\mu_{ii'}\bij i{i'}\ \ge\ 0\ .
\end{equation*}
There are $N(N+1)/2$ Bell values, and each of them is a sum of coefficients that we can read off from the list of terms. So the test takes polynomial time.
\end{proof}

When three RHS terms cross pairwise, a multiflow that locks all of them need not exist. For every way in which three splits can cross pairwise, a graph without such a multiflow is given in~\cite[Theorem~A.4]{Headrick:2020gyq}. For the three RHS terms of $Q_5$ it is the graph of Figure~\ref{fig:example}. The three multiflows of Figure~\ref{fig:flows} lock two of the terms each, and in each of them the remaining term stays unlocked because the path through the edge $z_1z_2$ crosses the marked minimal cut three times. The six outer edges have room for paths of total weight $3$, and each of the three terms has the entropy $3$. So in a multiflow that locks all three terms, every path joins two elements that all three terms separate. The only such pairs are $C$ and $E$, $B$ and $D$, and $A$ and $\pur$, the ends of the solid paths in Figure~\ref{fig:flows}. All these paths run through the edge $z_1z_2$, which has room for the weight $1$ only.

The same can be seen in the entropies. Since a set and its complement have the same entropy, subadditivity, used twice, gives $S(ADE)-S(A)-S(\pur)\le S(ABC)$, and in the same way $S(ACD)-S(B)-S(D)\le S(ABC)$ and $S(ABE)-S(C)-S(E)\le S(ABC)$. The inequality $Q_5$ claims that even the sum of the three differences is at most $S(ABC)$. In Figure~\ref{fig:example} each of the three differences is $1$, and $S(ABC)=1$ is the weight of the edge $z_1z_2$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.5pt},bw/.style={circle,draw,thick,fill=white,inner sep=2pt},one/.style={citeblue,line width=2.2pt},two/.style={brown!80!black,line width=1.3pt,dashed},thr/.style={teal!80!black,line width=1.3pt,densely dotted},ct/.style={black,line width=1.1pt}]
\foreach \dx/\nm/\sA/\sB/\sC/\sD/\sE/\sO/\ma/\mb/\lk in {0/(a)/two/two/one/thr/one/thr/210/30/{ADE,\ ACD},5.2/(b)/two/one/two/one/thr/thr/150/90/{ADE,\ ABE},10.4/(c)/one/two/two/thr/thr/one/90/-30/{ACD,\ ABE}} {
\begin{scope}[shift={(\dx,0)}]
\coordinate (v) at (-0.75,0); \coordinate (u) at (0.75,0);
\foreach \l/\a/\st in {A/90/\sA,B/150/\sB,C/210/\sC} {\draw[\st] (v)--++(\a:0.95) coordinate (e); \node[pt] at (e) {}; \node at ($(v)+(\a:1.24)$) {$\l$};}
\foreach \l/\a/\st in {D/90/\sD,E/30/\sE,\pur/-30/\sO} {\draw[\st] (u)--++(\a:0.95) coordinate (e); \node[pt] at (e) {}; \node at ($(u)+(\a:1.24)$) {$\l$};}
\draw[one] (v)--(u);
\draw[ct] ($(v)+(\ma:0.55)+(\ma+90:0.2)$)--($(v)+(\ma:0.55)+(\ma-90:0.2)$);
\draw[ct] (0,-0.2)--(0,0.2);
\draw[ct] ($(u)+(\mb:0.55)+(\mb+90:0.2)$)--($(u)+(\mb:0.55)+(\mb-90:0.2)$);
\node[bw] at (v) {}; \node[bw] at (u) {};
\node at (0,1.45) {\nm}; \node[font=\small] at (0,-1.05) {locks $\lk$};
\end{scope}}
\end{tikzpicture}
\caption{Three multiflows on the graph of Figure~\ref{fig:example}. Each consists of three paths of weight $1$, drawn solid, dashed and dotted. The black marks show a minimal cut for the term that is not locked, which is $ABE$ in~(a), $ACD$ in~(b) and $ADE$ in~(c).}\label{fig:flows}
\end{figure}

The inequality $Q_5$ shows that nonnegative Bell values are no longer enough either. We then need another reason why an inequality is false, one that can be turned around and used for design. A proof by contraction gives a map between the two sides of a valid inequality, and so we ask what goes wrong with such a map for~$Q_5$.

\subsection{Words and maps}\label{sec:maps}

The idea of a proof by contraction~\cite{Bao:2015bfa} is to cut the bulk along the minimal surfaces of all LHS terms at once, and to assemble cuts for the RHS terms from the resulting pieces. We first look at a case where this works, the strong subadditivity
\begin{equation}\label{eq:ssa}
S(AB)+S(BC)\ \ge\ S(B)+S(ABC)\ ,
\end{equation}
with the geometric proof of~\cite{Headrick:2007km}. In Figure~\ref{fig:ssa}(a) the minimal surfaces of $AB$ and $BC$ cut the bulk into four pieces. We label each piece by two bits. The first is $1$ if the piece lies on the side of $AB$, and the second is $1$ if it lies on the side of $BC$. For the RHS we glue the pieces together again, as in Figure~\ref{fig:ssa}(b). The piece $11$ alone is bounded by a surface for $B$, and the three pieces $11$, $10$ and $01$ together are bounded by a surface for $ABC$. These two surfaces consist of the same parts as those of $AB$ and $BC$, so the total area has not changed. The minimal surfaces of $B$ and $ABC$ can only be smaller, and this proves~\eqref{eq:ssa}.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.3pt}]
\begin{scope}
\draw (0,0) circle (1.6);
\draw[citeblue,very thick] ($(115:2.489)+(255:1.907)$) arc (255:335:1.907);
\draw[brown!80!black,very thick,dashed] ($(65:2.489)+(205:1.907)$) arc (205:285:1.907);
\foreach \t in {165,115,65,15} \node[pt] at (\t:1.6) {};
\foreach \t/\l in {140/A,90/B,40/C,-90/\pur} \node at (\t:1.88) {$\l$};
\node at (0,1.2) {$11$}; \node at (150:1.27) {$10$}; \node at (30:1.27) {$01$}; \node at (0,-0.35) {$00$};
\node at (-2.3,1.6) {(a)};
\end{scope}
\begin{scope}[shift={(6.6,0)}]
\begin{scope}\clip (0,0) circle (1.6); \fill[gray!18] (115:2.489) circle (1.907); \fill[gray!18] (65:2.489) circle (1.907); \clip (115:2.489) circle (1.907); \fill[gray!45] (65:2.489) circle (1.907);\end{scope}
\draw (0,0) circle (1.6);
\draw[very thick] ($(65:2.489)+(205:1.907)$) arc (205:236.5:1.907); \draw[very thick] ($(115:2.489)+(303.5:1.907)$) arc (303.5:335:1.907);
\draw[very thick,densely dotted] ($(115:2.489)+(255:1.907)$) arc (255:303.5:1.907); \draw[very thick,densely dotted] ($(65:2.489)+(236.5:1.907)$) arc (236.5:285:1.907);
\foreach \t in {165,115,65,15} \node[pt] at (\t:1.6) {};
\foreach \t/\l in {140/A,90/B,40/C,-90/\pur} \node at (\t:1.88) {$\l$};
\node[font=\small] at (0,1.2) {$(1,1)$}; \node[font=\footnotesize] at (150:1.13) {$(0,1)$}; \node[font=\footnotesize] at (30:1.13) {$(0,1)$}; \node[font=\small] at (0,-0.35) {$(0,0)$};
\node at (-2.3,1.6) {(b)};
\end{scope}
\end{tikzpicture}
\caption{The proof of~\eqref{eq:ssa} on a time slice of the bulk. (a) The minimal surfaces of $AB$ (solid) and $BC$ (dashed) cut the bulk into four pieces, labeled by their words. (b) The same surfaces, taken apart where they cross and joined into a surface for $B$ (solid) and one for $ABC$ (dotted). The pairs of numbers say whether a piece belongs to the region of $B$ and to that of $ABC$.}\label{fig:ssa}
\end{figure}

For a general inequality on a graph model $G$ we do the same with vertices in place of points of the bulk. We choose a minimal cut $M_l$ in $G$ for each LHS term $I_l$. The \emph{word} of a vertex $v$ is the string of bits $\word(v)$, one bit for each LHS term, with $\word(v)_l=1$ if $v\in M_l$ and $\word(v)_l=0$ otherwise. Vertices with the same word belong to the same piece. The boundary vertex of an element $i$ has the word $\word^i$ with $\word^i_l=[i\in I_l]$ in every graph model. In Figure~\ref{fig:ssa} the elements $A$, $B$, $C$ and $\pur$ have the words $10$, $11$, $01$ and $00$. On the way from one piece to another we have to cross the surface of every term at which their words differ. We count each crossing with the coefficient of the term, and this gives the distance between two words,
\begin{equation}\label{eq:d}
d(\word,\word')=\sum_l\alpha_l|\word_l-\word'_l|\ .
\end{equation}
The words $10$ and $01$ in Figure~\ref{fig:ssa}, for example, are at distance $2$. For $Q_5$ and the graph of Figure~\ref{fig:example} there are seven LHS terms and so the words have seven bits. We name the term $ABCDE$ by its other part, the purifier. The minimal cut for a single element is its boundary vertex alone, and that for $ABC$ consists of $A$, $B$, $C$ and $z_1$. The word of $z_1$ therefore has a single $1$, at the term $ABC$, and the word of $z_2$ has only zeros. They are at distance $1$, the coefficient of $ABC$. The word of a bulk vertex and that of an element next to it are at distance $1$ as well, since they differ only at the term of this element.

On the right each piece has to be assigned to one of the two sides of every term $J_r$, or in fractions to both. An assignment is a point $(\varphi_r)$ of the box $\prod_r[0,\beta_r]$, where $\varphi_r/\beta_r$ is the fraction of the piece that belongs to the region of the term $J_r$. We allow fractions because then a map as defined below exists exactly when the inequality is valid. For an element there is no choice. Its \emph{corner} $\cor(i)$ in the box has the coordinate $\beta_r$ if $i\in J_r$ and $0$ otherwise. Let $\Omega$ be a set of words that contains $\word^i$ for every element $i$. A \emph{real map} for $Q$ on $\Omega$ assigns to each word $\word\in\Omega$ a point $\varphi(\word)$ of the box, with $\varphi(\word^i)=\cor(i)$ for every element $i$, such that the \emph{contraction condition}
\begin{equation}\label{eq:contraction}
\|\varphi(\word)-\varphi(\word')\|_1\le d(\word,\word')
\end{equation}
holds for all $\word,\word'\in\Omega$. So two pieces that are close to each other on the left have to be assigned similarly on the right. In the example of Figure~\ref{fig:ssa} the box is a unit square, and $\varphi$ assigns to the words $11$, $10$, $01$ and $00$ the pairs in Figure~\ref{fig:ssa}(b). The words $10$ and $01$ are sent to the same point, and for all other pairs of words the two sides of~\eqref{eq:contraction} are equal. This is a real-valued form of the proof by contraction of~\cite{Bao:2015bfa}. On the set of all words it is, up to a rescaling of the coordinates, the real contraction map of~\cite{Grimaldi:2026sxp}. For two elements the condition says that their Bell value is nonnegative, since by~\eqref{eq:bell}
\begin{equation}\label{eq:belldist}
\bij i{i'}=d(\word^i,\word^{i'})-\|\cor(i)-\cor(i')\|_1\ .
\end{equation}

\begin{figure}[tp]
\centering
\begin{tikzpicture}[pt/.style={circle,fill,inner sep=1.6pt},bw/.style={circle,draw,thick,fill=white,inner sep=2.2pt},x={(2.5cm,0cm)},y={(1.25cm,0.92cm)},z={(0cm,2.1cm)}]
\foreach \x in {0,1} {\foreach \y in {0,1} {\foreach \z in {0,1} {\coordinate (c\x\y\z) at (\x,\y,\z);}}}
\foreach \a/\b in {000/010,000/001,001/101,010/110,101/111,110/111} {\draw[gray!55] (c\a)--(c\b);}
\foreach \a/\b in {011/111,011/001,011/010,100/110,100/101,100/000} {\draw[thick] (c\a)--(c\b);}
\draw[citeblue,dashed,very thick] (c011)--(c100);
\foreach \p/\l/\pos in {111/A/right,001/B/left,010/C/above left,110/D/right,000/\pur/left,101/E/right} {\node[pt] at (c\p) {}; \node[\pos] at (c\p) {$\l$};}
\node[bw] at (c011) {}; \node[above=3pt] at (c011) {$z_1$};
\node[bw] at (c100) {}; \node[below=3pt] at (c100) {$z_2$};
\begin{scope}[shift={(-1.35,0,0.1)},scale=0.42]
\draw[->] (0,0,0)--(1,0,0) node[right,font=\scriptsize] {$\varphi_1$ ($ADE$)}; \draw[->] (0,0,0)--(0,1,0) node[above right=-2pt,font=\scriptsize] {$\varphi_2$ ($ACD$)}; \draw[->] (0,0,0)--(0,0,1) node[above,font=\scriptsize] {$\varphi_3$ ($ABE$)};
\end{scope}
\end{tikzpicture}
\caption{The box of $Q_5$, a unit cube with one coordinate for each RHS term, and the corners of the six elements. Two corners are free. The neighbors $A$, $B$, $C$ of $z_1$ leave only one of them for $z_1$, and $D$, $E$, $\pur$ leave only the other for $z_2$ (thick edges). These two corners are at distance $3$ (dashed), but the words of $z_1$ and $z_2$ are at distance $1$.}\label{fig:cube}
\end{figure}

\begin{lemma}[{see~\cite{Avis:2021xnz,Grimaldi:2026sxp}}]\label{lem:estimate}
Let $G$ be a graph model with a choice of minimal cuts for the LHS terms of $Q$. If $Q$ has a real map on the set of the words of the vertices of $G$, then $Q\cdot S_G\ge0$.
\end{lemma}

\begin{proof}
An edge between $v$ and $v'$ leaves $M_l$ exactly if the words of its ends differ in the bit $l$, so its contribution to the LHS is its weight times $d(\word(v),\word(v'))$. For the RHS take a number $\vartheta$ with $0\le\vartheta<\beta_r$. The vertices $v$ with $\varphi_r(\word(v))>\vartheta$ form a $J_r$-cut, whose weight is at least $S_G(J_r)$. Integrating over $\vartheta$ and summing over $r$, we find that the RHS is at most the sum over all edges of the weight times $\|\varphi(\word(v))-\varphi(\word(v'))\|_1$. By~\eqref{eq:contraction} this is at most the LHS.
\end{proof}

A real map on all words thus proves that $Q$ is valid. We also need the converse, because we want to conclude that an inequality is false when no map exists.

\begin{lemma}[{see~\cite{Grimaldi:2026sxp,Zenodo_24752793,Martin_2026}}]\label{lem:duality}
If $Q$ is valid, it has a real map on every set $\Omega$ of words that contains the words $\word^i$ of all elements.
\end{lemma}

In the cited works this is proved for the set of all words. We give a proof in Appendix~\ref{app:dict}, along the lines of that in~\cite{Grimaldi:2026sxp}: if there is no real map, the obstruction can be read as the edge weights of a graph model on which $Q$ fails.

\emph{Why the example has no map.} We number the RHS terms of $Q_5$ as $J_1=ADE$, $J_2=ACD$ and $J_3=ABE$. The box is the unit cube of Figure~\ref{fig:cube}. The word of $z_1$ is at distance $1$ from those of $A$, $B$ and $C$, whose corners are $(1,1,1)$, $(0,0,1)$ and $(0,1,0)$. In each coordinate two of these corners agree and the third differs, so the distances of a point from the three corners add up to at least $3$, with equality only at $(0,1,1)$. Hence a real map has to send the word of $z_1$ to this point. In the same way it has to send the word of $z_2$, which is at distance $1$ from those of $D$, $E$ and $\pur$, to $(1,0,0)$. But these two points are at distance $3$, and the words of $z_1$ and $z_2$ are at distance $1$. Therefore no real map exists.

\subsection{Demands on three functions}\label{sec:demands}

To design such contradictions we want to say in a simple way what it means for a point to be close to a corner. Consider any inequality whose RHS has three terms with the same coefficient,
\begin{equation*}
m\big[S(J_1)+S(J_2)+S(J_3)\big]\ ,
\end{equation*}
where $m$ is an even integer, so that $\frac m2$ is an integer as well. The box is a cube of side $m$. We single out the third coordinate, combine the other two into their sum and their difference, and describe the points of the cube by
\begin{equation}\label{eq:coord}
h=\varphi_3-\tfrac m2\ ,\qquad k_1=\varphi_1+\varphi_2-m\ ,\qquad k_2=\varphi_2-\varphi_1\ .
\end{equation}
We call $h$ the \emph{height} and $k_1$ and $k_2$ the two \emph{counters}. The cube consists of the points with $|h|\le\frac m2$ and $|k_1|+|k_2|\le m$. Since $|a|+|b|=\max(|a+b|,|a-b|)$, distances in the cube are
\begin{equation}\label{eq:norm}
\|\varphi-\varphi'\|_1=|h-h'|+\max\big(|k_1-k_1'|,|k_2-k_2'|\big)\ .
\end{equation}
The height and the counters thus share the distance between two words: what a change of the height uses up is missing for the counters. Everything that follows is built on this competition. The two counters can change at the same time, since only the larger of the two changes counts. For example, the free corner of $z_1$ in Figure~\ref{fig:cube}, in a cube of side $m$, has $h=\frac m2$, $k_1=0$ and $k_2=m$, and that of $z_2$ has $h=-\frac m2$, $k_1=0$ and $k_2=-m$. Between them the height changes by $m$ and $k_2$ by $2m$, which gives the distance $3m$.

In the new coordinates the distance to a corner of the cube is a linear function. At each corner one counter is $\pm m$, the other is $0$, and the height is $\pm\frac m2$. For the corner with $k_1=\varepsilon m$, $k_2=0$ and $h=\sigma\frac m2$, where $\varepsilon$ and $\sigma$ are signs, \eqref{eq:norm} gives the distance
\begin{equation}\label{eq:cornerdist}
\big(\tfrac m2-\sigma h\big)+\max\big(m-\varepsilon k_1,|k_2|\big)=\tfrac32m-(\varepsilon k_1+\sigma h)\ ,
\end{equation}
because $|k_2|\le m-|k_1|$ in the cube. For the corners with $k_2=\varepsilon m$ the function is $\varepsilon k_2+\sigma h$. The eight corners thus correspond to the eight functions in Table~\ref{tab:corners}, and to be close to a corner means that its function is large.

\begin{table}[tp]
\centering
\begin{tabular}{|c|c|c||c|c|c|}
\hline
function & corner & contained in & function & corner & contained in\\
\hline\hline
$\phantom{-}k_1+h$ & $(m,m,m)$ & $J_1,J_2,J_3$ & $\phantom{-}k_2+h$ & $(0,m,m)$ & $J_2,J_3$\\
$\phantom{-}k_1-h$ & $(m,m,0)$ & $J_1,J_2$ & $\phantom{-}k_2-h$ & $(0,m,0)$ & $J_2$\\
$-k_1+h$ & $(0,0,m)$ & $J_3$ & $-k_2+h$ & $(m,0,m)$ & $J_1,J_3$\\
$-k_1-h$ & $(0,0,0)$ & none & $-k_2-h$ & $(m,0,0)$ & $J_1$\\
\hline
\end{tabular}
\tabcap
\caption{The eight corners $(\varphi_1,\varphi_2,\varphi_3)$ of the cube. The distance of a point to a corner is $\frac32m$ minus the value of the function on its left at this point. An element with this corner belongs to the RHS terms listed to the right of the corner.}\label{tab:corners}
\end{table}

What does the contraction condition say about these functions? This becomes simple if the LHS consists of two kinds of terms. First, every element $i$ has a term $S(i)$ of its own, with a coefficient $\alpha_i$. These terms give each word one \emph{private bit} for every element. The word of the element $i$ has a $1$ at its own private bit and $0$ at those of the others. A bulk piece has the private bits $0$, unless it is cut off together with a single element. Second, there are $K$ further terms with the coefficient $1$. They provide $K$ \emph{core bits}, and it is these bits in which we will later write the configurations of a machine. The \emph{core word} of a piece is the string $z\in\cube K$ of its core bits, and we write $x_i$ for the core word of the element $i$. For two core words let $d(z,z')$ be the number of bits in which they differ.

The word of a piece with the core word $z$ differs from the word of the element $i$ in the private bit of $i$ and in the core bits in which $z$ and $x_i$ differ. So the distance of the two words is $\alpha_i+d(z,x_i)$. Let $\lambda_i$ be the function that belongs to the corner of $i$, and $\lambda_i(z)$ its value at the point of the piece. By~\eqref{eq:cornerdist} the contraction condition reads $\frac32m-\lambda_i(z)\le\alpha_i+d(z,x_i)$, and we write it as
\begin{equation}\label{eq:meet}
\lambda_i(z)\ \ge\ \ell_i-d(z,x_i)\ ,\qquad\ell_i=\tfrac32m-\alpha_i\ .
\end{equation}
Thus the element $i$ demands that its function be at least $\ell_i$ at its own core word $x_i$, and at other words the demand is weaker by the distance. A larger coefficient $\alpha_i$ makes it weaker as well. We now turn this around: we choose the demands first, and read off the inequality from them.

\begin{definition}\label{def:demands}
A \emph{demand} $i$ consists of a core word $x_i\in\cube K$, one of the eight functions of Table~\ref{tab:corners}, denoted $\lambda_i$, and an integer $\ell_i\le\frac m2$, its \emph{level}. Let $\Dem$ be a list of at least two demands. The inequality $Q(\Dem)$ has one element for each demand, and any one of them serves as the purifier. It reads
\begin{equation}\label{eq:QD}
Q(\Dem):\qquad\sum_{\eta=1}^{K}S(V_\eta)+\sum_i\alpha_iS(i)\ \ge\ m\big[S(J_1)+S(J_2)+S(J_3)\big]\ ,\qquad\alpha_i=\tfrac32m-\ell_i\ ,
\end{equation}
where $V_\eta$ is the set of elements $i$ for which the bit $\eta$ of $x_i$ is $1$, and $J_r$ is the set of elements whose function has the term $J_r$ in the column ``contained in'' of Table~\ref{tab:corners}.
\end{definition}

In $Q(\Dem)$ a term may occur several times, and we also allow the trivial terms $S(\emptyset)=S(\V)=0$. We may collect equal terms and drop trivial ones, since the value on every graph model stays the same.

We recover the example, multiplied by $2$ because $m$ has to be even. The term $2S(ABC)$ is a sum of two terms $S(ABC)$ and gives two core bits, which are $1$ at $z_1$ and $0$ at $z_2$. So we take $K=2$, $m=2$, the core words $z_1=11$ and $z_2=00$, and the six demands
\begin{equation}\label{eq:exdem}
\begin{split}
\text{at }z_1:\qquad&A:\ k_1+h\ge1\ ,\qquad B:\ -k_1+h\ge1\ ,\qquad C:\ k_2-h\ge1\ ;\\
\text{at }z_2:\qquad&D:\ k_1-h\ge1\ ,\qquad\pur:\ -k_1-h\ge1\ ,\qquad E:\ -k_2+h\ge1\ .
\end{split}
\end{equation}
All coefficients $\frac32m-\ell_i$ are $2$, and with Table~\ref{tab:corners} we see that $Q(\Dem)$ is twice~\eqref{eq:Q5}. The contradiction is now visible in the height. The demands of $A$ and $B$ add up to $h\ge1$ at $z_1$, and those of $D$ and $\pur$ to $h\le-1$ at $z_2$. So the height falls by at least $2$ from $z_1$ to $z_2$, which is the whole distance between these words, and nothing is left for the counters. But the demand of $C$ forces $k_2\ge2$ at $z_1$, and that of $E$ forces $k_2\le-2$ at $z_2$.

In general a real map gives three functions $h,k_1,k_2$ on core words, and the contraction condition between two pieces limits their changes. Let $X\subseteq\cube K$ be a set of core words. Three real functions $h,k_1,k_2$ on $X$ are \emph{admissible} if
\begin{equation}\label{eq:adm}
|h(z)-h(z')|+\max\big(|k_1(z)-k_1(z')|,|k_2(z)-k_2(z')|\big)\ \le\ d(z,z')\qquad\text{for all }z,z'\in X\ ,
\end{equation}
and if $|h|\le\frac m2$ and $|k_1|+|k_2|\le m$. They \emph{meet} the demand $i$ on $X$ if~\eqref{eq:meet} holds for all $z\in X$. By~\eqref{eq:adm} the value of $\lambda_i$ changes by at most $d(z,z')$ between $z$ and $z'$. If $x_i\in X$, the condition~\eqref{eq:meet} therefore holds on all of $X$ as soon as $\lambda_i(x_i)\ge\ell_i$. So a demand has to be checked only at its own word, and it is felt at all others.

\needspace{8\baselineskip}
\begin{proposition}\label{prop:dict}
Let $\Dem$ be a list of demands.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The inequality $Q(\Dem)$ is valid if and only if there are admissible functions on $\cube K$ that meet all demands of $\Dem$.
\item Suppose that all Bell values of $Q(\Dem)$ are nonnegative. Every graph model $G$ has a set of \emph{core words}, at most as many as $G$ has bulk vertices, with the following property: if there are admissible functions on a set $X$ that contains the core words of $G$, and they meet all demands of $\Dem$ on $X$, then $Q(\Dem)$ holds on $G$.
\end{enumerate}
\end{proposition}

We have seen the main step, and the rest of the proof is in Appendix~\ref{app:dict}. Part~(a) will tell us that an inequality is false if its demands contradict each other. Part~(b) says that a graph with few bulk vertices tests the functions at few words only. So even if the demands contradict each other, the inequality holds on all small graphs, provided that the contradiction needs many words. A related criterion, in which the entropies of single parties on the LHS also pay for the distance to a corner, is given in~\cite[Proposition~14]{Canli_2026}.

For $Q_5$ the contradiction needs two words. A graph model with a single bulk vertex has at most one core word $z$, and we need the three functions at this word only. We take $(h,k_1,k_2)=(1,0,2)$ for $z=11$, $(-1,0,-2)$ for $z=00$, and $(0,0,0)$ for the other two words, which are at distance $1$ from both $z_1$ and $z_2$. All six demands are met in the form~\eqref{eq:meet}, and so $Q_5$ holds on every graph model with at most one bulk vertex. Can we arrange demands so that the contradiction needs exponentially many words?

\section{Machines and exponentially large graphs}\label{sec:machines}

\subsection{The token}\label{sec:token}

In $Q_5$ the height has to fall between $z_1$ and $z_2$, and this uses up the whole distance between the two words. We now repeat this step many times. We take $q\ge2$ core words $z_1,\dots,z_q$ in a row, such that any two neighbors differ in two bits. For example, $z_j$ can be the word of $q+1$ bits that has ones at the bits $j$ and $j+1$ only. Let the signs $\sigma_j$ alternate, $\sigma_j=+1$ for odd $j$ and $\sigma_j=-1$ for even $j$. At each word $z_j$ we put the two demands
\begin{equation}\label{eq:chain}
k_1+\sigma_jh\ \ge\ 1\ ,\qquad-k_1+\sigma_jh\ \ge\ 1\ .
\end{equation}
They add up to $\sigma_jh\ge1$. So the height is at least $1$ at the first word, at most $-1$ at the second, at least $1$ at the third, and so on. The counter $k_1$ only serves to force the height, since $h$ alone does not occur among the eight functions. The other counter gets one demand at each end of the row,
\begin{equation}\label{eq:chainends}
k_2-\sigma_1h\ \ge\ 1\quad\text{at }z_1\ ,\qquad-k_2-\sigma_qh\ \ge\ 1\quad\text{at }z_q\ ,
\end{equation}
which force $k_2\ge2$ at $z_1$ and $k_2\le-2$ at $z_q$.

These demands contradict each other, for the following reason. A proof by contraction has to give every piece of the bulk a number, the value of $k_2$, and the numbers of two pieces may differ by at most the distance of their words. But from each word of the row to the next the height changes by at least $2$. This is the whole distance, and by~\eqref{eq:adm} nothing is left for a change of $k_2$. So $k_2$ has the same value at all $q$ words, although the demand at the first word asks for a larger value than the demand at the last word allows. We call this surplus the \emph{token}. The first word hands it out, every step passes it on because the height leaves no room to lose it, and the last word refuses it. With $m=2$ the inequality of these demands is therefore false, by Proposition~\ref{prop:dict}(a).

For $q=2$ we have $Q_5$ again, multiplied by $2$ as in~\eqref{eq:exdem}. The words are now $110$ and $011$, which only adds a trivial term and names one of the terms $S(ABC)$ by its complement. Figure~\ref{fig:example} shows a violating graph for this case. The bulk vertices, one for each word, are joined in a row, and each has an edge to every element whose demand sits at its word. The same recipe works for every $q$: with unit weights the two sides are $6q+2$ and $6q+6$. On the left each of the $2q+2$ edges to an element costs $2$, its coefficient, and each of the $q-1$ edges along the row costs $2$, the number of bits that change. On the right each of the three terms has the coefficient $2$ and the entropy $q+1$. The entropy cannot be larger, because each $J_r$ consists of $q+1$ elements with one edge each, and the proof of Theorem~\ref{thm:run}(a) will show that it cannot be smaller.

But every word of the row costs two elements, so the violating graph is only about as large as the inequality itself. How can a few demands serve very many words?

\subsection{Machines}\label{sec:machdef}

We give the words a memory. A \emph{machine} has finitely many \emph{states}, some pairs of which are joined by \emph{links}. Every state $a$ has a sign $\sigma_a=\pm1$, which will be the sign of the height at $a$, and linked states have opposite signs. The memory is a tape. It consists of $\nu$ \emph{cells}, and each cell holds one symbol of a finite alphabet of its own. Each state \emph{reads} certain cells, possibly none, and prescribes one symbol for each of them. A \emph{configuration} consists of a state and a tape on which the cells read by the state hold the prescribed symbols. A \emph{move} leads from a configuration of a state $a$ to one of a linked state $b$. The cells read by both states are rewritten from the symbols of $a$ to those of $b$. All other cells keep their symbols, so a cell that only $b$ reads has to hold the right symbol already. Every move can be reversed. A \emph{run} is a sequence of configurations in which each one after the first is obtained from the one before by a move. No order of the moves is prescribed: a run may take any allowed move, also backwards. The row of Section~\ref{sec:token} is the run of a machine with $q$ states and no tape.

As our running example we take a machine $\Mac_1$ whose only task is to change a $0$ into a $1$. It has one cell with the symbols $0$ and $1$. The state $\st0_1$ reads the cell with the symbol $0$, the state $\st1_1$ reads it with the symbol $1$, and the move from $\st0_1$ to $\st1_1$ does the work. The index $1$ is the number of the cell. A machine with more cells will have to choose after each change which cell comes next. For this it returns to a state that reads nothing, a \emph{hub}. We need two hubs because the sign changes on every move: if the machine leaves the positive hub $\st H$ and passes through $\st0_1$ and $\st1_1$, its next state has to be negative, and we call it $\st H'$. The states are linked in the circle $\st H'$, $\st H$, $\st0_1$, $\st1_1$, $\st H'$, with the signs $-,+,-,+,-$. The machine starts in $\st H'$ with the tape $0$ and ends there with the tape $1$.

\emph{Core words.} What do the core words of the configurations have to achieve? The token is passed on if the height uses up the whole distance on every move, as in the row. We let the height go from $g$ to $-g$ or back, for one integer $g\ge1$, and so every move has to change exactly $2g$ bits. Configurations of different states that no move joins have to be farther apart, since otherwise the token could pass between them as well.

The tape is written in \emph{tape bits}. A cell has one tape bit for each of its symbols, and the bit of the symbol that it holds is $1$ while its other bits are $0$. We write $\ones z$ for the number of ones among the tape bits of a core word $z$. For a configuration it is always the number $\nu$ of cells, whatever is written on the tape, and this will allow two demands to serve all configurations of a state. The state is written in \emph{control bits}. Each state $a$ has a set $B_a$ of control bits, which are $1$ in its configurations while all other control bits are $0$. In every cell that a move rewrites, two tape bits change. To keep all moves equally long, two linked states therefore share more control bits if the move between them rewrites more cells. Let $\rho_{ab}$ be the number of cells that the move between $a$ and $b$ rewrites, that is, the cells that both states read with different symbols. We require that
\begin{equation}\label{eq:control}
|B_a|=g+1\ ,\qquad|B_a\cap B_b|=\begin{cases}1+\rho_{ab}&\text{if $a$ and $b$ are linked,}\\0&\text{otherwise,}\end{cases}
\end{equation}
for all states $a\ne b$. A move then has the length
\begin{equation}\label{eq:movelength}
2(g+1)-2(1+\rho_{ab})+2\rho_{ab}=2g\ ,
\end{equation}
and configurations of two states without a link differ in at least $2g+2$ bits. Such sets exist if $g$ is large enough: give each link $1+\rho_{ab}$ bits of its own, which belong to its two states, and fill up each set with bits that belong to one state only. For $\Mac_1$ we can take $g=2$, and the five configurations of its run have the core words
\begin{equation}\label{eq:words}
\begin{array}{ccccc}
(\st H',0)&(\st H,0)&(\st0_1,0)&(\st1_1,1)&(\st H',1)\\
1000101\,|\,10&1100010\,|\,10&0111000\,|\,10&0011100\,|\,01&1000101\,|\,01
\end{array}
\end{equation}
with the control bits before the bar and the two tape bits after it. On each move four bits change. From now on we do not distinguish between a configuration and its core word.

\emph{Demands for all configurations of a state.} At every configuration of a state $a$ we want the height to have the sign $\sigma_a$ and at least the size $g$. In the row this was done by the demands~\eqref{eq:chain}, which kept $k_1$ close to $0$. Now we let $k_1$ stay close to the number of ones among the tape bits, which is $\nu$, and we want
\begin{equation}\label{eq:pin}
k_1+\sigma_ah\ \ge\ g+\nu\quad\text{and}\quad-k_1+\sigma_ah\ \ge\ g-\nu\qquad\text{at every configuration of $a$.}
\end{equation}
Together the two give $\sigma_ah\ge g$. A pair of demands for every configuration would be too expensive. But a demand is felt at all other words, and equally at words that are equally far away. So two demands can serve all configurations of $a$ at once, if we place them at words that have the same distance from all of these. Let $\up a$ and $\lo a$ be the core words that have the control bits of $a$ and the prescribed symbols in the cells that $a$ reads, and whose tape bits in all other cells are all $1$ and all $0$, respectively. These words are not configurations if $a$ does not read all cells, since they show several symbols or none in a cell. Every configuration $z$ of $a$ lies between the two words, and
\begin{equation}\label{eq:updown}
d(z,\up a)=\ones{\up a}-\nu\ ,\qquad d(z,\lo a)=\nu-\ones{\lo a}\ .
\end{equation}
A demand at $\up a$ is weaker at $z$ by the first of these distances. To obtain $k_1+\sigma_ah\ge g+\nu$ at $z$ we thus have to ask for the level $g+\ones{\up a}$ at $\up a$, and in the same way for the level $g-\ones{\lo a}$ of the other function at $\lo a$. In both cases the counter $k_1$ is asked to agree with the number of ones at the word of the demand. This is the task of $k_1$ from now on: it counts the ones among the tape bits.

The counter $k_2$ counts the ones as well, because the two counters will exchange their roles in Section~\ref{sec:gates}, and in addition it counts the token. Let a \emph{start word} $s$ and an \emph{end word} $t$ be given, two configurations of some states. A token of one unit is enough for a contradiction, so we want $k_2\ge\nu+1$ at $s$ and $k_2\le\nu$ at $t$. The functions in Table~\ref{tab:corners} contain the height too, and as in~\eqref{eq:chainends} we take it with the sign opposite to that of the state. Since $\sigma_ah\ge g$, the bounds $k_2-\sigma_ah\ge\nu+1-g$ at $s$ and $-k_2-\sigma_ah\ge-\nu-g$ at $t$ are sufficient. Table~\ref{tab:demands} collects all demands.

\begin{table}[tp]
\centering
\begin{tabular}{|l|c|c|c|}
\hline
demand & word & function & level\\
\hline\hline
upper demand of the state $a$ & $\up a$ & $\phantom{-}k_1+\sigma_ah$ & $g+\ones{\up a}$\\
lower demand of the state $a$ & $\lo a$ & $-k_1+\sigma_ah$ & $g-\ones{\lo a}$\\
start demand, $s$ at the state $a$ & $s$ & $\phantom{-}k_2-\sigma_ah$ & $\ones s+1-g$\\
end demand, $t$ at the state $a$ & $t$ & $-k_2-\sigma_ah$ & $-\ones t-g$\\
\hline
\end{tabular}
\tabcap
\caption{The demands of a machine. Each state has an upper and a lower demand, and the start word and the end word have one demand each. For configurations $\ones s=\ones t=\nu$.}\label{tab:demands}
\end{table}

\begin{definition}\label{def:QM}
The inequality $Q_\Mac$ of a machine $\Mac$ with a start word, an end word and a choice of $g$ and of the sets $B_a$ as in~\eqref{eq:control} is the inequality $Q(\Dem)$ of the demands in Table~\ref{tab:demands}, with $m=2K$, where $K$ is the number of core bits.
\end{definition}

With $m=2K$ the cube is large enough for counters that count core bits, and the levels are at most $K=\frac m2$, as Definition~\ref{def:demands} requires, since there are at least $g+1$ control bits. The inequality has two elements for each state of $\Mac$ and two more, however many configurations there are.

We say that a configuration is \emph{reached} if there is a run from $s$ to it. If $t$ is reached, the demands contradict each other as in the row: by~\eqref{eq:pin} the height changes by at least $2g$ on every move, which is the whole distance, and so $k_2$ is constant along the run (Figure~\ref{fig:run}(a)). But it would have to be at least $\nu+1$ at $s$ and at most $\nu$ at $t$.

So $Q_\Mac$ is false if the end word is reached, and the natural candidate for a violating graph is the run itself. The \emph{graph of a run} $z_1,\dots,z_q$ from $s$ to $t$ has one bulk vertex for each $z_j$, and these are joined in this order to a path. The bulk vertex of $z_j$ is also joined to the boundary vertices of the upper and the lower demand of its state, the first bulk vertex to that of the start demand, and the last one to that of the end demand (Figure~\ref{fig:run}(b)). All edges have weight $1$. A boundary vertex has several edges if the run visits its state several times, and no edge if the run never visits it.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[x={(2.55cm,0cm)},y={(0cm,0.52cm)},pt/.style={circle,fill,inner sep=1.4pt},bw/.style={circle,draw,thick,fill=white,inner sep=2.2pt},lab/.style={font=\scriptsize}]
\begin{scope}
\draw[gray!50] (-0.15,0)--(4.15,0);
\foreach \y/\l in {2/g,-2/-g} {\draw[gray!50,dashed] (-0.15,\y)--(4.15,\y); \node[left,font=\scriptsize] at (-0.17,\y) {$\l$};}
\draw[citeblue,very thick] (0,-2)--(1,2)--(2,-2)--(3,2)--(4,-2);
\foreach \x/\y in {0/-2,1/2,2/-2,3/2,4/-2} {\fill[citeblue] (\x,\y) circle (1.9pt);}
\node[citeblue,font=\small] at (0.36,0.45) {$h$};
\foreach \x/\l/\t in {0/\st H'/0,1/\st H/0,2/\st0_1/0,3/\st1_1/1,4/\st H'/1} {\node[font=\small] at (\x,-3.15) {$\l\ ,\ \t$};}
\node[lab,anchor=east] at (-0.2,-3.15) {state, tape};
\node[lab,anchor=east] at (-0.2,-4.05) {$k_1,\ k_2$};
\foreach \x in {0,...,4} {\node[font=\small] at (\x,-4.05) {$1,\ 2$};}
\node[font=\small] at (2,-5.25) {(a)};
\end{scope}
\begin{scope}[shift={(0,-9.2)}]
\foreach \x in {0,...,4} {\coordinate (z\x) at (\x,0); \draw (z\x)--(\x-0.2,2) node[pt] {}; \draw (z\x)--(\x+0.2,2) node[pt] {}; \node[lab] at (\x-0.22,2.6) {up}; \node[lab] at (\x+0.22,2.6) {low};}
\draw[thick] (z0)--(z4);
\draw (z0)--(-0.42,0) node[pt] {} node[left,lab] {start}; \draw (z4)--(4.42,0) node[pt] {} node[right,lab] {end};
\foreach \x [evaluate=\x as \y using \x+1] in {0,...,3} {\draw[citeblue,line width=1.2pt,rounded corners=3pt] ($(\x+0.2,2)+(0.03,-0.12)$)--($(\x,0)+(0.05,0.17)$)--($(\y,0)+(-0.05,0.17)$)--($(\y-0.2,2)+(-0.03,-0.12)$);}
\draw[citeblue,line width=1.2pt,rounded corners=3pt] (-0.4,0.17)--(-0.05,0.17)--(-0.21,1.85);
\draw[citeblue,line width=1.2pt,rounded corners=3pt] (4.4,0.17)--(4.05,0.17)--(4.21,1.85);
\foreach \x in {0,...,4} {\node[bw] at (z\x) {}; \pgfmathtruncatemacro{\k}{\x+1} \node[font=\small] at (\x,-0.95) {$z_{\k}$};}
\node[font=\small] at (2,-2.1) {(b)};
\end{scope}
\end{tikzpicture}
\caption{The run of the machine $\Mac_1$. (a) The height uses the full distance $2g$ on every move, so $k_2$ keeps the value $\nu+1=2$ that the start demand forces and the end demand forbids. (b) The graph of the run. The blue paths, one for each move and one at each end, join demands with opposite signs of $h$ and show that $J_3$ has an entropy of at least $6$.}\label{fig:run}
\end{figure}

\needspace{6\baselineskip}
\begin{theorem}\label{thm:run}
Let $\Mac$ be a machine with a start word $s$ and an end word $t$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If there is a run with $q$ configurations from $s$ to $t$, then $Q_\Mac\cdot S_G\le-1$ on the graph $G$ of the run, which has $q$ bulk vertices.
\item If $t$ is not reached, then $Q_\Mac$ is valid.
\end{enumerate}
\end{theorem}

To ask whether $Q_\Mac$ is valid is therefore to ask whether the machine can get from its start to its end. The token is handed out in both cases, and only the run decides whether it makes the inequality false.

\begin{proof}[Proof of \textup{(a)}]
\emph{The LHS.} We bound each entropy from above by choosing a cut. For a core bit $\eta$ take the bulk vertices $z_j$ with the bit $\eta$ equal to $1$, together with the boundary vertices of $V_\eta$. For a term $S(i)$ take the boundary vertex of $i$ alone. We then count for each edge how often it is cut, with the coefficients of the terms. An edge between $z_j$ and $z_{j+1}$ is cut $2g$ times by~\eqref{eq:movelength}. The edge between $z_j$ and the boundary vertex of a demand $i$ costs $d(z_j,x_i)+\alpha_i$, with $\alpha_i=\frac32m-\ell_i$. For the two edges at $z_j$ to the upper and the lower demand of its state $a$ we obtain from~\eqref{eq:updown} and Table~\ref{tab:demands}
\begin{equation*}
\begin{split}
&\big(\ones{\up a}-\nu\big)+\tfrac32m-\big(g+\ones{\up a}\big)=\tfrac32m-g-\nu\ ,\\
&\big(\nu-\ones{\lo a}\big)+\tfrac32m-\big(g-\ones{\lo a}\big)=\tfrac32m-g+\nu\ ,
\end{split}
\end{equation*}
together $3m-2g$ for every state and every tape. The edges to the start and the end demand cost $\frac32m-(\nu+1-g)$ and $\frac32m+\nu+g$, together $3m+2g-1$. The sum of all costs is
\begin{equation}\label{eq:lhsrun}
q\ (3m-2g)+(q-1)\ 2g+3m+2g-1=3m(q+1)-1\ .
\end{equation}

\emph{The RHS.} We show that each $J_r$ has an entropy of at least $q+1$, by finding $q+1$ paths between the two sides of $J_r$ that have no edge in common. Every cut for $J_r$ then contains an edge of each path. For $J_1$ and $J_2$ we use at each $z_j$ the path of two edges between the upper and the lower demand of its state, and in addition the path from the start demand through all bulk vertices to the end demand. By Table~\ref{tab:corners} both $J_1$ and $J_2$ separate the upper from the lower demand, and also the start demand, with the function $k_2\mp h$, from the end demand, with $-k_2\mp h$.

For $J_3$ only the sign of $h$ in the function matters. The two demands of a state $a$ have the sign $\sigma_a$, and a start or end demand at $a$ has the sign $-\sigma_a$. The paths are the blue ones in Figure~\ref{fig:run}(b). For $1\le j<q$ a path leads from the lower demand at $z_j$ through $z_j$ and $z_{j+1}$ to the upper demand at $z_{j+1}$. One more path leads from the start demand through $z_1$ to the upper demand at $z_1$, and one from the lower demand at $z_q$ through $z_q$ to the end demand. Consecutive states have opposite signs, so $J_3$ separates the ends of each of these $q+1$ paths. Hence the RHS of $Q_\Mac$ is at least $3m(q+1)$, and with~\eqref{eq:lhsrun} the value of $Q_\Mac$ is at most $-1$.
\end{proof}

Why is the violation one unit, however long the run is? A configuration together with one move costs $3m-2g+2g=3m$ on the left, and it adds one path for each $J_r$ and hence $3m$ on the right. So the length of the run cancels, since the height uses up exactly the distance of every move. What remains is the difference between the two ends, one unit more handed out than accepted. All weights of a graph can be multiplied by a common factor, so only ratios have a meaning. As we will see in Proposition~\ref{prop:ends}, the violation is equal to the entropy of the start element for every length of the run, and it is the fraction $1/(3m(q+1))$ of the right-hand side. For the machine $\Mac_1$, with $K=9$, $m=18$ and a run of $q=5$ configurations, the two sides are $323$ and $324$.

For part~(b) we need functions that meet all demands when the end word is not reached. At a configuration of a state $a$ we take $h=\sigma_ag$ and $k_1=\nu$, and we let $k_2$ be $\nu+1$ if the configuration is reached and $\nu$ if it is not. There is room for the token to disappear between the reached and the other configurations. By~\eqref{eq:control} two configurations of different states have the distance $2g$ only if a move joins them. Then both are reached or neither is, since every move can be reversed. All other pairs are farther apart or have the same height. By Proposition~\ref{prop:dict}(a) we need the functions on all core words, since the pieces of a geometry can have any of them. We derive and verify the formulas in Appendix~\ref{app:map}, for the machines of this section and for those of the next at once.

Functions of the same kind bound the violation on every graph by the entropies of the two ends.

\begin{proposition}\label{prop:ends}
Let $\Mac$ be a machine with a start word $s$ and an end word $t$, and let $i_s$ and $i_t$ be the elements of the start and the end demand. On every graph model $G$
\begin{equation}\label{eq:ends}
Q_\Mac\cdot S_G\ \ge\ -\min\big\{S_G(i_s)\,,\,S_G(i_t)\big\}\ ,
\end{equation}
with equality on the graph of a run from $s$ to $t$. Therefore, if $t$ is reached, $Q_\Mac$ becomes valid when the coefficient of $S(i_s)$ or that of $S(i_t)$ is raised by $1$, and it stays false when one of them is raised by less.
\end{proposition}

\begin{proof}
The bound says that $Q_\Mac$ becomes valid if $S(i_s)$ or $S(i_t)$ is added to its LHS. Adding $S(i_s)$ lowers the level of the start demand by one unit and takes the token away, and we choose the functions as above, but with $k_2=\nu$ at all configurations. If $S(i_t)$ is added, the end demand accepts the token, and we choose $k_2=\nu+1$ at all configurations. In Appendix~\ref{app:map} we see that these functions, extended to all core words, meet all demands. On the graph of a run the value is at most $-1$ by Theorem~\ref{thm:run}(a), and $S_G(i_s)$ and $S_G(i_t)$ are at most $1$, since one edge of weight $1$ ends at each of the two boundary vertices. So the bound is attained there. If one of the two coefficients is raised by $\delta<1$, the value on this graph is at most $-1+\delta<0$.
\end{proof}

Before we turn to the size of the graphs, we record two properties of $Q_\Mac$ that are needed later and proved in Appendix~\ref{app:map} as well.

\begin{lemma}\label{lem:rhs}
All Bell values of $Q_\Mac$ are nonnegative. Suppose that every cell is read by some state, that some state reads no cell, and that states of both signs occur. Then $J_1,J_2,J_3$ are three different splits, and none of them is a term on the LHS of $Q_\Mac$.
\end{lemma}

\subsection{A run of exponential length}\label{sec:critical}

The length of a run bounds the size of the smallest violating graph from above. Is there a smaller graph that violates the same inequality? A configuration that some run goes around is not needed. So let $s\ne t$, suppose that $t$ is reached, and call a configuration \emph{critical} if every run from $s$ to $t$ passes through it. The start word and the end word are critical themselves.

\begin{proposition}\label{prop:critical}
Let $s\ne t$. If $\Mac$ has $p$ critical configurations, then $Q_\Mac$ holds on every graph model with fewer than $p$ bulk vertices.
\end{proposition}

To see why, we take a critical configuration $u$ of a state $b$ and give the token only to configurations that a run from $s$ can reach without passing through $u$. The end word is not among them. The functions described after Theorem~\ref{thm:run}, with the token given out in this way, then have to violate some condition, since $Q_\Mac$ is false. They do so only close to $u$, where the height uses up the distance while $k_2$ has to drop, or, for $u=s$, where the start demand asks for the token. Suppose that we go away from $u$ by changing its control bits, or the tape bits of the cells that $b$ reads. With each bit the height returns by one unit towards $0$, and after $g$ such changes it is $0$ and $k_2$ is free to drop. A change in a cell that $b$ does not read costs the height nothing, so there $k_2$ can drop at once. We therefore define the \emph{region} $\Reg_u$ of $u$. A core word belongs to it if it agrees with $u$ on all tape bits of the cells that $b$ does not read, and differs from $u$ in fewer than $g$ of the other bits. For a hub of $\Mac_1$, where $g=2$, the region consists of the configuration $u$ and the $7$ words with one wrong control bit. On a graph model without a core word in $\Reg_u$ the functions still prove the inequality. So a violating graph needs a piece of the bulk close to every critical configuration.

\begin{lemma}\label{lem:delete}
Let $s\ne t$ and let $u$ be a critical configuration. There are admissible functions on $\cube K\setminus\Reg_u$ that meet all demands of $\Mac$ on this set.
\end{lemma}

The proof is in Appendix~\ref{app:delete}. The regions of different critical configurations have no word in common. A graph model with fewer than $p$ bulk vertices has fewer than $p$ core words, so it misses one of the $p$ regions, and Proposition~\ref{prop:dict}(b) shows that the inequality holds on it. This proves Proposition~\ref{prop:critical}, with the details in the appendix.

If all configurations of some run are critical, the two bounds agree. What we need now is a small machine with such a run of exponential length. A run is long if the machine has to go through all $2^n$ contents of a tape with $n$ cells and can take no shortcut. The first idea may be to let it count in binary, but then a carry can change many cells in one step.

Our machine $\Mac_n$ has $n$ cells with the symbols $0$ and $1$, and it changes one cell at a time. It follows the rule of the Chinese rings puzzle~\cite{Hoeck_2017}: the first cell may always be changed, and the cell $j\ge2$ may be changed exactly if the cell $j-1$ holds a $1$ and the cells before it hold $0$. This rule arranges all $2^n$ tapes in a single line, called a \emph{Gray code}, in which neighbors differ in one cell (Figure~\ref{fig:gray}(b)).

\begin{lemma}\label{lem:gray}
Let $\Gamma_n$ be the graph whose vertices are the tapes in $\cube n$ and whose edges are the changes allowed by the rule. Then $\Gamma_n$ is a path with $2^n-1$ edges from $0\cdots0$ to $0\cdots01$.
\end{lemma}

This is well known, see e.g.~\cite{Hoeck_2017}, where the cells are written in the reverse order. It follows by induction, since the rule for the cells before $n$ does not involve the cell $n$. The tapes with a $0$ in the cell $n$ and those with a $1$ form two copies of $\Gamma_{n-1}$, and the only change of the cell $n$ joins their ends $0\cdots01$.

The states of $\Mac_n$ implement the rule. Besides the positive hub $\st H$ and the negative hub $\st H'$, which are linked and read nothing, there are a negative state $\st0_j$ and a positive state $\st1_j$ for each cell $j$. Both read the cells before $j$ with the symbols that the rule requires, and they read $0$ and $1$, respectively, in the cell $j$. The move between them rewrites this cell. The states $\st0_j$ are linked to $\st H$ and the states $\st1_j$ to $\st H'$ (Figure~\ref{fig:gray}(a)). The start word $s$ is the configuration of $\st H'$ with the tape $0\cdots0$, and the end word $t$ is that of $\st H'$ with the tape $0\cdots01$. We take $g=\max(n,2)$, the least value for which~\eqref{eq:control} can be satisfied. A hub shares one bit with each of its $n+1$ neighbors, the states $\st0_j$ and $\st1_j$ share two bits with each other and one with a hub, and all these bits are different. We write $Q_n$ for the inequality $Q_{\Mac_n}$.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[st/.style={circle,draw,thick,minimum size=0.74cm,inner sep=0pt,font=\small},ps/.style={st,fill=white},ng/.style={st,fill=gray!22},tp/.style={font=\small,inner sep=1.5pt}]
\begin{scope}
\node[ps] (H) at (0,0) {$\st H$}; \node[ng] (K) at (4.2,0) {$\st H'$};
\foreach \j/\y in {1/1.35,2/-1.05,3/-2.35} {\node[ng] (Z\j) at (1.35,\y) {$\st0_{\j}$}; \node[ps] (O\j) at (2.85,\y) {$\st1_{\j}$}; \draw[thick,double,double distance=1.6pt] (Z\j)--(O\j);}
\draw[thick] (H)--(K);
\foreach \j in {1,2,3} {\draw[thick] (H)--(Z\j); \draw[thick] (O\j)--(K);}
\node[font=\small] at (2.1,-3.35) {(a)};
\end{scope}
\begin{scope}[shift={(6.6,0)}]
\foreach \k/\t in {0/000,1/100,2/110,3/010} {\node[tp] (a\k) at (1.75*\k,0.75) {$\t$};}
\foreach \k/\t in {0/001,1/101,2/111,3/011} {\node[tp] (b\k) at (1.75*\k,-1.55) {$\t$};}
\draw[thick] (a0)--(a1) node[midway,above,font=\scriptsize] {$1$}; \draw[thick] (a1)--(a2) node[midway,above,font=\scriptsize] {$2$}; \draw[thick] (a2)--(a3) node[midway,above,font=\scriptsize] {$1$};
\draw[thick] (b0)--(b1) node[midway,below,font=\scriptsize] {$1$}; \draw[thick] (b1)--(b2) node[midway,below,font=\scriptsize] {$2$}; \draw[thick] (b2)--(b3) node[midway,below,font=\scriptsize] {$1$};
\draw[thick] (a3)--(b3) node[midway,right,font=\scriptsize] {$3$};
\node[font=\scriptsize,above=1pt] at (a0.north) {start}; \node[font=\scriptsize,below=1pt] at (b0.south) {end};
\node[font=\small] at (2.6,-3.35) {(b)};
\end{scope}
\end{tikzpicture}
\caption{The Gray-code machine for $n=3$. (a) Its states, the positive ones white and the negative ones gray, and its links. The double links rewrite a cell. (b) The path $\Gamma_3$ through all tapes, with the number of the cell that changes on each edge. A run from the start to the end has to follow this path and visits $27$ configurations.}\label{fig:gray}
\end{figure}

Let $q_1=5$ and $q_n=7\cdot2^{n-1}-1$ for $n\ge2$.

\begin{theorem}\label{thm:size}
For every $n\ge1$ the inequality $Q_n$ has $4n+5$ parties and three RHS terms. It holds on every graph model with fewer than $q_n$ bulk vertices, and it fails on a graph model with $q_n$ bulk vertices and unit weights.
\end{theorem}

For $n=1$ this is the running example, with $9$ parties and $5$ bulk vertices.

\begin{proof}
\emph{Terms.} There are $2n+2$ states, so $Q_n$ has $2(2n+2)+2=4n+6$ elements, one of which is the purifier. The hypotheses of Lemma~\ref{lem:rhs} hold, since the cell $j$ is read by $\st0_j$ and the two hubs have opposite signs and read nothing.

\emph{Every configuration of the run is critical.} Consider the graph $\Lambda$ whose vertices are the configurations of $\Mac_n$ and whose edges are the moves. We write $(\st H,y)$ for the configuration of $\st H$ with the tape $y$, and so on. For a fixed tape $y$, the configurations with this tape form a tree: $(\st H,y)$ and $(\st H',y)$ are joined to each other, and the configurations of the states $\st0_j$ and $\st1_j$ that fit $y$ are leaves at $(\st H,y)$ and at $(\st H',y)$. The other moves rewrite a cell. They join $(\st0_j,y)$ to $(\st1_j,y')$, where $y'$ is $y$ with the cell $j$ changed from $0$ to $1$, and there is exactly one such move for each edge of $\Gamma_n$. Thus $\Lambda$ consists of trees, one for each tape, that are joined by single edges along the path $\Gamma_n$. Hence $\Lambda$ is itself a tree. There is exactly one run from $s$ to $t$ without repetitions, and every run from $s$ to $t$ passes through all of its configurations.

\emph{The length of the run.} The run changes the tape along $\Gamma_n$, in $2^n-1$ steps. A step that changes a cell $j$ from $0$ to $1$ consists of the three moves $\st H\to\st0_j\to\st1_j\to\st H'$, and a step that changes it from $1$ to $0$ takes the reverse way from $\st H'$ to $\st H$. In addition the machine sometimes has to move from one hub to the other between two steps. We count these moves in Appendix~\ref{app:delete}, and find that the run has exactly $q_n$ configurations.

By Theorem~\ref{thm:run}(a), $Q_n$ fails on the graph of this run, which has $q_n$ bulk vertices and unit weights. Since the run has $q_n$ critical configurations, Proposition~\ref{prop:critical} gives the statement on smaller graph models.
\end{proof}

Now we can say how much the small graphs miss. For $n\ge2$ the construction above gives $K=2n^2+2n+1$ core bits, and the element of the start demand has the coefficient $\frac32m-(n+1-g)=3K-1$ in $Q_n$. Every graph model with fewer than $q_n$ bulk vertices accepts this coefficient, but by Proposition~\ref{prop:ends} the least value for which the inequality is valid is $3K$. For $n=10$ these are the numbers $662$ and $663$ of the introduction, and $q_{10}=3583$.

A false inequality that all small graphs satisfy also separates them from an extreme ray of the cone.

\begin{corollary}\label{cor:rays}
Let $N\ge9$ and $n=\lfloor(N-5)/4\rfloor$. Some extreme ray of $\HEC_N$ is realized only by graph models with at least $q_n\ge2^{(N-4)/4}$ bulk vertices. It does not lie in the cone generated by the entropies of all graph models with fewer than $q_n$ bulk vertices.
\end{corollary}

The proof is in Appendix~\ref{app:delete}. The corollary bears on a question of~\cite{Avis:2021xnz}: how many vertices, boundary vertices included, are needed to realize every extreme ray of $\HEC_N$, and does the base-$2$ logarithm of this number have an upper bound that is polynomial in $N$? The logarithm is at least $(N-4)/4$, which is compatible with such an upper bound.

A search for violations among small graphs thus misses some false inequalities. But this is only one way of testing an inequality, and a cleverer algorithm might avoid graphs altogether.

\section{Exponential time}\label{sec:gates}

To exclude every fast algorithm we have to put more into an inequality than a machine that runs through the contents of its tape. In the machines of Section~\ref{sec:machines} a configuration is reached as soon as one of its neighbors is, so these machines know only a logical OR. We now add a logical AND. A new kind of state, the gate, lets a run pass only if a second run has arrived at a certain place. This is enough to simulate every computation that takes exponential time.

\subsection{Gates}\label{sec:gateex}

A state passes the token on because its two demands together force the height. If we take the upper demand away, the height can give way and the token is lost, unless a second run supplies the missing demand. We call such a state a gate.

As the smallest example we take three states $\st X$, $\st G$ and $\st Z$ without a tape, with the signs $+,-,+$ and with links between $\st X$ and $\st G$ and between $\st G$ and $\st Z$. The gate is $\st G$. The start word belongs to $\st X$ and the end word to $\st Z$. We take $g=1$, and there are no tape bits, so $\nu=0$. The demands of $\st X$ and $\st Z$ then give $h\ge1$ at both states, and the start and the end demand give $k_2\ge1$ at $\st X$ and $k_2\le0$ at $\st Z$.

\emph{The gate is closed.} If $\st G$ had both demands, the token would be carried from $\st X$ through $\st G$ to $\st Z$ and the inequality would be false. With the lower demand alone, all that is asked at $\st G$ is
\begin{equation}\label{eq:gatelow}
-k_1-h\ \ge\ 1\ .
\end{equation}
The height at $\st G$ can now be $-\frac12$, if at the same time $k_1=-\frac12$. On each of the two moves the height then uses $\frac32$ of the distance $2$. This leaves $\frac12$ for the second counter, which falls from $1$ at $\st X$ to $\frac12$ at $\st G$ and to $0$ at $\st Z$. The token has been lost on the way, in two halves, and all demands are met (Figure~\ref{fig:gate}(a)).

\emph{The gate is open.} The gate works as an ordinary state again if the missing demand $k_1-h\ge1$ is supplied from elsewhere. This is a lower bound for the first counter, so the run that is to open the gate has to carry its token in $k_1$. We therefore use states of a second \emph{type}, for which the two counters exchange their tasks: $k_2$ takes part in forcing the height, and $k_1$ carries the token.

Give the gate a \emph{partner} $\st G^*$ of the second type with the same sign and the same control bits. One additional control bit, the \emph{type bit}, tells the two apart, so their words are at distance $1$. The partner has both of its demands, $k_2-h\ge1$ and $-k_2-h\ge1$, and they force $-h\ge1$. Suppose that a token of the second type has arrived at $\st G^*$. For the first type the start demand $k_2-\sigma_ah\ge\nu+1-g$ expresses that the token is present, and for the second type $k_1$ takes the place of $k_2$. At $\st G^*$, where the sign is $-1$, this reads $k_1+h\ge0$. Adding twice the inequality $-h\ge1$ we find
\begin{equation}\label{eq:gatetwo}
k_1-h\ \ge\ 2\quad\text{at }\st G^*\ ,\qquad\text{and therefore}\qquad k_1-h\ \ge\ 1\quad\text{at }\st G\ ,
\end{equation}
since the function changes by at most $1$ over the distance $1$. The second inequality is exactly the upper demand that was taken away from $\st G$. So the token is carried from $\st X$ to $\st Z$, where the end demand refuses it, and the inequality is false (Figure~\ref{fig:gate}(b)).

\begin{figure}[tp]
\centering
\begin{tikzpicture}[st/.style={circle,draw,thick,minimum size=0.78cm,inner sep=0pt,font=\small},gt/.style={st,fill=gray!25},vl/.style={font=\scriptsize,align=center}]
\foreach \sx/\va/\vg/\vc/\vs/\lab in {0/{$(1,0,1)$}/{$(-\frac12,-\frac12,\frac12)$}/{$(1,0,0)$}/{$(-1,0,0)$}/{(a)},7.6/{$(1,0,1)$}/{$(-1,0,1)$}/{$(1,0,1)$}/{$(-1,1,0)$}/{(b)}} {
\begin{scope}[shift={(\sx,0)}]
\node[st] (A) at (0,0) {$\st X$}; \node[gt] (G) at (2.4,0) {$\st G$}; \node[st] (C) at (4.8,0) {$\st Z$}; \node[st] (S) at (2.4,-1.9) {$\st G^*$};
\draw[thick] (A)--(G)--(C); \draw[thick,dashed] (G)--(S);
\node[vl,above=2pt] at (A.north) {\va}; \node[vl,above=2pt] at (G.north) {\vg}; \node[vl,above=2pt] at (C.north) {\vc}; \node[vl,right=3pt] at (S.east) {\vs};
\node[font=\small] at (2.4,-2.95) {\lab};
\end{scope}}
\draw[citeblue,very thick,->] (8.6,-1.9)--(9.55,-1.9) node[midway,above,font=\scriptsize] {token};
\end{tikzpicture}
\caption{A gate $\st G$ (gray) with its partner $\st G^*$ of the second type. Solid lines are links, with words at distance $2$, and the dashed line has length $1$. The numbers in brackets are the values $(h,k_1,k_2)$. (a) Without a token at $\st G^*$ the second counter falls from $1$ to $0$, and all demands are met. (b) A token at $\st G^*$, here $k_1=1$, forces $h=-1$ at the gate, and the token of the first type arrives at $\st Z$, against the end demand $k_2\le0$.}\label{fig:gate}
\end{figure}

\emph{Machines with gates.} We now allow any number of gates, and we list what changes in comparison with Section~\ref{sec:machines}. The conditions on the sets $B_a$ in this paragraph are needed only in the appendices. Every state has a type $\tau\in\{1,2\}$, which tells us the counter that carries the token there, $k_2$ for type $1$ and $k_1$ for type $2$. We write $\obar\tau$ for the other type. Links join only states of the same type. Every gate $\st G$ has a partner $\st G^*$ of its own, which has the other type and the same sign, and reads the same cells with the same symbols. States that are not gates, the partners included, are called \emph{ordinary}. A gate and its partner share one set of control bits, so a link between the partners of two gates would also bring the words of the two gates close to each other. We therefore require that no link joins members of two different pairs. Otherwise the sets $B_a$ are chosen as before. If $a$ or its partner is linked to $b$ or its partner, then $B_a$ and $B_b$ have $1+\rho_{ab}$ bits in common. If there is no such link and $a$ and $b$ do not form a pair, they are disjoint. If both types occur, there is the additional type bit, with the value $0$ for type $1$ and $1$ for type $2$. For a configuration $z$ of a gate or a partner let $z^*$ be the word that differs from $z$ only in the type bit. It is a configuration of the other member of the pair, with the same tape.

The end word $t$ is a configuration of an ordinary state. When we simulate a computation, we will need runs that start with very many different tapes, and we cannot afford a start demand for each of them. Again one demand at the word $\up a$ serves all configurations of $a$ at once. So we allow one or several start words. A \emph{start word} is a configuration of an ordinary state, or it is the word $\up a$ of an ordinary state $a$. The latter means that the machine can start in every configuration of $a$. A token that arrives at a gate has to wait there until the gate is open.

\begin{definition}\label{def:reached}
The \emph{reached} configurations are the smallest set of configurations with the following two properties. Each start word that is a configuration is reached, and if $\up a$ is a start word, all configurations of $a$ are reached. If $z$ is reached and \emph{open}, and a move leads from $z$ to $v$, then $v$ is reached. Here a configuration $z$ of a gate is open if $z^*$ is reached, and configurations of ordinary states are always open.
\end{definition}

For a machine without gates this is the notion of Section~\ref{sec:machdef}. The demands are those of Table~\ref{tab:demands}, with two changes: for a state of type $\tau$ the counter $k_\tau$ takes the place of $k_1$ and the counter $k_{\obar\tau}$ that of $k_2$, and a gate has no upper demand. There is one start demand for each start word. We write $Q_\Mac$ for the inequality of these demands, again with $m=2K$. Lemma~\ref{lem:rhs} holds with ordinary states in place of states, as we show in Appendix~\ref{app:map}.

\begin{theorem}\label{thm:gates}
Let $\Mac$ be a machine with gates, with start words and an end word as above. The inequality $Q_\Mac$ is valid if and only if the end word is not reached.
\end{theorem}

If the end word is reached, we follow the tokens to it as in the example. At an open gate the token of the partner supplies the missing demand, and on every move the height uses up the whole distance. If the end word is not reached, we give functions that meet all demands. At a gate that does not open, the size of the height and both counters are lowered by $\frac12$, as in Figure~\ref{fig:gate}(a). The proof is in Appendix~\ref{app:map}.

Validity now encodes both the logical AND and the logical OR: an ordinary configuration is reached if one of its neighbors passes the token on, and a gate passes it on if the gate and its partner are both reached.

\subsection{Rule systems and their machines}\label{sec:rules}

It remains to simulate every computation that takes exponential time. Such a computation may use an exponential amount of memory, whereas the tape of our machine has to stay short, since every cell adds to the length of the inequality. But a long computation can be replaced by one with little memory if the machine is allowed to branch. The reason, given in~\cite{Chandra_1981}, is that the content of a cell at one time is determined by a few neighboring cells one step earlier. To check what a cell contains, a branching machine guesses the contents of these cells and checks each of them in a branch of its own, and so on back to the input. Each branch remembers only a time, a position and a symbol, and this takes little memory even if there are exponentially many times and positions. Recall that a Turing machine has finitely many states and a head that reads and writes the cells of a tape one at a time. In an \emph{alternating machine} a step may have several possible outcomes, and each state is marked existential or universal. A \emph{snapshot} of the machine consists of the state, the position of the head and the content of the tape. A snapshot in an accepting state accepts. One in an existential state accepts if at least one of its possible successors accepts, and one in a universal state if all of them do. Since a computation may run in circles, the accepting snapshots are defined as the smallest set with these properties. By a theorem of~\cite{Chandra_1981} the problems decided by alternating machines whose memory is bounded by a polynomial in the length of the input are exactly those in EXPTIME. An existential state is an OR, and a universal state is an AND, for which we have built the gates.

A snapshot is a string of symbols, and a step replaces a few neighboring symbols by others. This suggests a simpler form. A \emph{rule system} has $\nu$ cells with finite alphabets, and finitely many rules. A \emph{block} prescribes the symbols of some of the cells. A rule consists of a block $P$ and of zero, one or two further blocks $P_1$, $P_2$ on the same cells. If a tape $y$ matches $P$, let $y[P_i]$ be the tape in which the symbols on these cells have been replaced by those of $P_i$. The \emph{accepted} tapes are the smallest set with the following property: if $y$ matches the block $P$ of a rule and all tapes $y[P_i]$ of this rule are accepted, then $y$ is accepted. A rule without further blocks accepts every tape that matches $P$.

For example, take two cells with the symbols $0$ and $1$ and three rules. The first says that $10$ is accepted if both $00$ and $11$ are accepted. The other two rules accept $00$ and $11$ outright. Then the accepted tapes are $00$, $11$ and $10$. If one of the last two rules is removed, $10$ is no longer accepted.

\begin{lemma}\label{lem:rules}
Deciding whether a given tape is accepted by a given rule system is EXPTIME-hard, that is, every problem in EXPTIME can be translated into it in polynomial time.
\end{lemma}

The proof is in Appendix~\ref{app:rules}. An existential state gives one rule for each possible step, and a universal state gives a single rule that asks for all its steps at once.

For a rule system and a tape $y_0$ we now build a machine with gates whose end word is reached exactly if $y_0$ is accepted. The machine works backwards. It starts from the tapes that are accepted outright and goes on to those that are accepted because of them, and so the tape $y_0$, the input of the computation, belongs to the end word. For each type $\tau$ there is a hub $\st H_\tau$, a state that reads nothing, and the configuration of $\st H_\tau$ with the tape $y$ will be reached exactly if $y$ is accepted. There is one of each type because the runs that open the gates of one type have the other type.

Figure~\ref{fig:rule} shows how the rule of the example is used. A run of type $1$ starts with the tape $10$ in a state $\st E$ and wants to arrive at the hub $\st H_1$. On its way it has to pass two gates that read $10$. The state $\st D$ stands between them because linked states have opposite signs and no link may join two gates. Each gate is opened by a run of the other type, which comes from the other hub $\st H_2$ with the tape $00$ or $11$. As a hub reads nothing, a move from it rewrites no cell. The runs therefore pass through the states $\st A_1$ and $\st A_2$, which read $00$ and $11$, and the move from there to the partner of the gate changes the tape to $10$. So both gates are open exactly if both tapes are accepted. The other two rules provide states $\st E$ that read $00$ and $11$ and are linked to the hubs directly.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[st/.style={circle,draw,thick,minimum size=0.78cm,inner sep=0pt,font=\small},gt/.style={st,fill=gray!25},lab/.style={font=\scriptsize}]
\node[st] (S) at (0,1.5) {$\st E$}; \node[gt] (t1) at (2.2,1.5) {$\st G_1$}; \node[st] (D) at (4.4,1.5) {$\st D$}; \node[gt] (t2) at (6.6,1.5) {$\st G_2$}; \node[st] (H) at (8.8,1.5) {$\st H_1$};
\node[st] (u1) at (2.2,-0.1) {$\st G_1^*$}; \node[st] (u2) at (6.6,-0.1) {$\st G_2^*$}; \node[st] (a1) at (3.3,-1.35) {$\st A_1$}; \node[st] (a2) at (5.5,-1.35) {$\st A_2$}; \node[st] (K) at (4.4,-2.6) {$\st H_2$};
\draw[thick] (S)--(t1)--(D)--(t2)--(H); \draw[thick,dashed] (t1)--(u1); \draw[thick,dashed] (t2)--(u2);
\draw[thick] (u1)--(a1)--(K); \draw[thick] (u2)--(a2)--(K);
\node[lab,anchor=south] at (t1.north) {reads $10$}; \node[lab,anchor=south] at (t2.north) {reads $10$}; \node[lab,anchor=east] at (u1.west) {reads $10$}; \node[lab,anchor=west] at (u2.east) {reads $10$}; \node[lab,anchor=east] at (a1.west) {reads $00$}; \node[lab,anchor=west] at (a2.east) {reads $11$};
\node[lab,anchor=east] at (-0.7,1.5) {type $1$}; \node[lab,anchor=east] at (-0.7,-1.35) {type $2$};
\draw[citeblue,thick,->] (0.55,1.28)--(1.65,1.28); \draw[citeblue,thick,->] (2.75,1.28)--(3.85,1.28); \draw[citeblue,thick,->] (4.95,1.28)--(6.05,1.28); \draw[citeblue,thick,->] (7.15,1.28)--(8.25,1.28);
\foreach \x in {1.1,3.3,5.5,7.7} {\node[lab,text=citeblue,anchor=north] at (\x,1.24) {$10$};}
\draw[citeblue,thick,->] (3.98,-2.42)--(3.42,-1.80); \draw[citeblue,thick,->] (4.82,-2.42)--(5.38,-1.80); \draw[citeblue,thick,->] (2.98,-1.22)--(2.42,-0.58); \draw[citeblue,thick,->] (5.82,-1.22)--(6.38,-0.58);
\node[lab,text=citeblue,anchor=north east] at (3.7,-2.1) {$00$}; \node[lab,text=citeblue,anchor=north west] at (5.1,-2.1) {$11$};
\node[lab,text=citeblue,anchor=south east] at (2.4,-0.95) {$00\to10$}; \node[lab,text=citeblue,anchor=south west] at (6.4,-0.95) {$11\to10$};
\node[lab,anchor=west] at (4.95,-2.62) {reached with $00$ and with $11$};
\end{tikzpicture}
\caption{The rule that accepts $10$ if $00$ and $11$ are accepted, for the type $\tau=1$. Solid lines are links, and dashed lines join a gate (gray) to its partner. Blue arrows are runs, with the tapes they carry.}\label{fig:rule}
\end{figure}

In the same way the machine has for each rule and each type a chain of states that ends at the hub of this type, with one gate for each further block. The start words are the words $\up{\st E}$ of all states $\st E$, and the end word is the configuration of $\st H_1$ with the tape $y_0$. The complete list of states is given in Appendix~\ref{app:rules}.

\begin{lemma}\label{lem:reduction}
The end word is reached if and only if $y_0$ is accepted.
\end{lemma}

If $y$ is accepted by a rule, the runs of the other type open the gates, and the run from $\st E$ goes through. The other direction needs more care, because all moves can be reversed and a run may enter a chain from its far end or turn around in the middle. Here it helps that an open gate remembers why it is open: if $\st G_i$ is reached and open with the tape $y$, then $y[P_i]$ is accepted. A run that has passed all gates of a chain thus shows that the rule applies to $y$. The proof is in Appendix~\ref{app:rules}.

We can now state how hard it is to decide validity. As input we take the \emph{list of terms}: for each term its set of parties and its coefficient. We let the coefficients be integers written in unary, so that a coefficient $k$ costs $k$ symbols. This makes the input longer and the problem easier, and hardness for this form implies hardness for coefficients written in the usual way. That validity can be decided at all in exponential time is seen from the search for a real map. It can be written as a linear program on neighboring words, as is noted in~\cite{Grimaldi:2026sxp}, and the number of words is exponential in the number of terms.

\begin{proposition}\label{prop:upper}
The validity of an inequality given as a list of terms is decided in exponential time, also when the coefficients are written in binary.
\end{proposition}

The details are in Appendix~\ref{app:dict}.

\begin{theorem}\label{thm:exptime}
Deciding the validity of an inequality given as a list of terms with coefficients in unary is EXPTIME-complete. This holds already for inequalities with three RHS terms and equal coefficients on the RHS.
\end{theorem}

\begin{proof}
The upper bound is Proposition~\ref{prop:upper}. For the hardness we note that EXPTIME is closed under exchanging the answers yes and no. By Lemma~\ref{lem:rules} it is therefore enough to translate a rule system and a tape $y_0$ in polynomial time into an inequality that is valid exactly if $y_0$ is not accepted. By Theorem~\ref{thm:gates} and Lemma~\ref{lem:reduction} the inequality $Q_\Mac$ of the machine built above has this property.

In Appendix~\ref{app:rules} we verify that the list of terms is computed in polynomial time, and that the hypotheses of Lemma~\ref{lem:rhs} are satisfied, so that the RHS really consists of three terms.
\end{proof}

In terms of the number of parties the theorem takes the following form.

\begin{corollary}\label{cor:time}
There are a constant $c>0$ and a polynomial $\pi$ such that no deterministic algorithm decides in time $O(2^{cN})$ the validity of inequalities on $N$ parties that are given as lists of at most $\pi(N)$ terms with coefficients in unary of size at most $\pi(N)$. This holds already for inequalities with three RHS terms and equal coefficients on the RHS.
\end{corollary}

The reason is that some problems are known to need exponential time~\cite{Hartmanis_1965} (see e.g.~\cite{Allender_1998}), and that the number of parties of our inequality grows only linearly with the memory of the machine that it simulates. The proof is in Appendix~\ref{app:rules}.

\section{Every pattern}\label{sec:pattern}

The inequalities of the last two sections have three RHS terms, but we cannot choose how these terms cross. In Theorem~\ref{thm:main}(b) the pattern is prescribed. Three splits give each point of a pattern three bits, one for each split. An element of an inequality with three RHS terms has three bits as well, which are its corner in units of $m$ and which we call its \emph{label}. We can place an element at a point that carries the same label. But the elements of $Q_\Mac$ use many corners, whereas a pattern may offer only some labels. How can we move an element to another corner without losing what we know about the inequality?

The example shows how. Consider two elements $i$ and $i'$, one of them the purifier, and the inequality $S(i)\ge3S(i)$. It is false, since on the Bell pair of $i$ and $i'$ it fails by $1<3$. We regard the three terms on the right as three splits $J_1,J_2,J_3$ that all separate $i$ from $i'$, and we put $i$ at the corner $(0,1,1)$ and $i'$ at the opposite corner $(1,0,0)$. These are the two free corners in Figure~\ref{fig:cube}. Now we replace $i$ by three elements $A$, $B$, $C$ at the three neighboring corners, and $i'$ by $D$, $E$, $\pur$ at the neighbors of the other corner. If we add the entropies of the six elements to the LHS, we obtain
\begin{equation*}
ABC+A+B+C+D+E+ABCDE\ \ge\ ADE+ACD+ABE\ ,
\end{equation*}
and this is $Q_5$. The violating graph has changed in the same way. The Bell pair had the boundary vertices of $i$ and $i'$, and in their place the graph of Figure~\ref{fig:example} has the bulk vertices $z_1$ and $z_2$, each held there by three new elements. Both violations are $2$. So the violation of $S(i)\ge3S(i)$ on a Bell pair has become a violation that Bell pairs do not see, and no element is left at the two free corners.

The same step is possible for any element of an inequality $Q$ whose RHS is $m[S(J_1)+S(J_2)+S(J_3)]$. We replace $i$ by three elements $i_1,i_2,i_3$, a \emph{triple}, as follows. In every LHS term that contains $i$, all three take its place. In $J_r$ the element $i_r$ is put on the side opposite to that of $i$, and the other two on the side of $i$, for $r=1,2,3$. So the corner of $i_r$ differs from that of $i$ in the coordinate $r$ only. For each $J_r$ one of the three now lies on the wrong side, and cutting it off costs at most its own entropy. To pay for this we add $m[S(i_1)+S(i_2)+S(i_3)]$ to the LHS. If $i$ was the purifier, one of the three takes over this role.

\begin{lemma}\label{lem:triples}
Let $Q'$ be obtained from $Q$ by replacing an element by a triple.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $Q$ fails on some graph model, so does $Q'$.
\item If $Q$ holds on every graph model with fewer than $p$ bulk vertices, so does $Q'$.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:sb}. For~(a) the old boundary vertex becomes a bulk vertex, as in the example, and for~(b) the three new elements and their minimal cut are merged into one. The lemma can be applied to one element after another, since the LHS of $Q$ is arbitrary and the RHS of $Q'$ has the same form with the same $m$. It remains to find out which labels a pattern can offer.

\begin{lemma}[{see~\cite[Appendix~A.2]{Headrick:2020gyq}}]\label{lem:shapes}
Let three splits of a finite set of points cross pairwise. Choose a side of each split, and give each point the label in $\cube3$ that records on which of the three sides it lies. After a suitable choice of the sides, the set $W$ of these labels has one of the following two shapes.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $W$ contains the four labels $000$, $110$, $101$, $011$ with an even number of ones.
\item $W$ consists of the six labels other than $011$ and $100$.
\end{enumerate}
\end{lemma}

\begin{proof}
Two splits cross exactly when $W$, projected to the two corresponding coordinates, takes all four values. So all three projections of $W$ are full. Choosing the other side of a split reflects one coordinate. If $W$ contains all four labels with an even number of ones, it has the first shape. If it contains all four with an odd number, a reflection of one coordinate leads to the first shape. Otherwise $W$ misses a label $\xi$ with an even and a label $\zeta$ with an odd number of ones. They differ in one or in three coordinates. If they differed in one coordinate only, the projection that forgets this coordinate would miss their common image. So $\zeta$ is the opposite of $\xi$. The same argument for any other missing label shows that a missing label with an even number of ones is the opposite of $\zeta$, and one with an odd number the opposite of $\xi$. So $\xi$ and $\zeta$ are the only missing labels, and after reflections they are $011$ and $100$.
\end{proof}

The smallest example of the first shape has four points $A$, $B$, $C$, $\pur$ and the splits given by $AB$, $AC$ and $BC$. For these splits the inequality $A+B+C+ABC\ge AB+AC+BC$ holds with equality on all Bell pairs, and it fails by $4<6$ on the graph model with one bulk vertex and four edges of weight $1$~\cite{Canli_2026}. An example of the second shape is $Q_5$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}(b)}]
Take three splits in $\mathcal F$ that cross pairwise, with sides and labels as in Lemma~\ref{lem:shapes}. It is enough to find inequalities with the RHS $m[S(J_1)+S(J_2)+S(J_3)]$ for which the label of every element belongs to $W$. We then place each element, the purifier included, at a point with this label. The set $J_r$ consists of the elements on the chosen side of the $r$th split, so $S(J_r)$ is the term given by this split, and the inequality has the pattern $\mathcal F$.

\emph{Choice of the triples.} Let $\Mac$ be the machine $\Mac_n$ or the machine of a rule system. In $Q_\Mac$ we replace elements by triples, one after the other. For the first shape we replace every element whose label has an odd number of ones. The three neighbors of such a label have an even number, so afterwards all labels belong to $W$. For the second shape we replace the elements with the labels $011$ and $100$. Their neighbors are the other six labels, and so all labels belong to $W$ again. We call the resulting inequality $\trp Q_\Mac$. Its RHS consists of three different terms, none of which cancels against the LHS, as we show in Appendix~\ref{app:sb}.

\emph{Part}~(i). Let $\Mac=\Mac_n$. By Theorem~\ref{thm:size} and Lemma~\ref{lem:triples}, $\trp Q_\Mac$ is false and holds on every graph model with fewer than $q_n$ bulk vertices, and $q_n\ge2^n$. For the first shape it has $8n+9$ parties, and for the second only $4n+7$, because a single element has to be replaced. The count is in Appendix~\ref{app:sb}.

\emph{Part}~(ii). By Proposition~\ref{prop:upper} validity is decided in exponential time. Whether a given inequality has the pattern $\mathcal F$ can be decided in exponential time as well, by trying all placements, since $\mathcal F$ is fixed. For the hardness let $\Mac$ be the machine of a rule system. By Lemma~\ref{lem:triples}(a), and by its part~(b) for all $p$, the inequality $\trp Q_\Mac$ is valid exactly if $Q_\Mac$ is. Replacing elements by triples at most triples their number, and it adds at most three terms with the coefficient $m$ for each element. So $\trp Q_\Mac$ is computed in polynomial time too.
\end{proof}

Since the number of parties grows at most by a constant factor, Corollary~\ref{cor:time} holds in the same way for the inequalities with a fixed pattern in which three splits cross pairwise.

Many inequalities of interest are \emph{superbalanced}, which means that all their Bell values vanish. The work~\cite{He:2020xuo} studies this property for all valid inequalities that are not sums of others, except subadditivity. The inequalities constructed so far do not have this property, but with the triples of the first shape it can be arranged, and the problem stays as hard.

\begin{corollary}\label{thm:sb}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $n\ge2$ there is a false superbalanced inequality on $8n+9$ parties that holds on every graph model with fewer than $7\cdot2^{n-1}-1$ bulk vertices.
\item Deciding the validity of superbalanced inequalities given as lists of terms with coefficients in unary is EXPTIME-complete.
\end{enumerate}
\end{corollary}

The inequalities are obtained from $\trp Q_\Mac$ by subtracting mutual informations, as we show in Appendix~\ref{app:sb}.

\section{Conclusions}\label{sec:conclusions}

We asked when a holographic entropy inequality is easy to check. The answer was found to depend on how the terms on the right-hand side cross. Without three pairwise crossing terms it is enough to test the Bell pairs, as was known~\cite{Canli_2026}. For every way in which three terms can cross pairwise, the smallest geometry that violates a false inequality can be exponentially large in the number of parties. Deciding validity is then EXPTIME-complete, when the inequality is given as the list of its terms. One mechanism is behind both statements. On every move of a machine the height, one of the coordinates of a contraction map, uses up the whole distance that the map is allowed. So a token handed out at the start cannot be lost before the end, where the inequality refuses it.

Multiple lines of generalization lie open. First, we leave open the complexity for inequalities given by the vector of all $2^N-1$ coefficients, which is asked for in~\cite{Avis:2021xnz}. Our inequalities do not show that this problem is hard. Their number of terms is polynomial in $N$, so validity is decided in a time $2$ to the power of a polynomial in $N$ (Proposition~\ref{prop:upper}). Compared with the exponential length of the vector this is only a little more than polynomial. Second, the violations found here are small compared with the two sides of the inequality, and the coefficients grow with the machine. For inequalities with three RHS terms the Bell pairs are a sufficient test for large violations. Let such an inequality hold on all Bell pairs. On a graph model any two of its RHS terms are locked by a multiflow, by the locking theorem of Section~\ref{sec:bell}, and the average of the three multiflows obtained in this way carries at least two thirds of each RHS term and at most the entropy of every LHS term. The inequality holds for this average, and so the LHS is at least two thirds of the RHS on every graph model. Let now $0<\varepsilon<\frac13$ be fixed. How hard is it, for three RHS terms, to distinguish the valid inequalities from those whose LHS is less than $1-\varepsilon$ times the RHS on some graph model? We have treated neither this question nor inequalities with bounded coefficients. Finally, our inequalities are built for the purpose. We do not know whether exponentially large graphs are also needed to expose false inequalities close to the facets, the inequalities that bound the cone. We relegate such questions to future work.

\appendix

\section{Real maps and demands}\label{app:dict}

In this appendix we prove Lemma~\ref{lem:duality} and Propositions~\ref{prop:dict} and~\ref{prop:upper}.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:duality}}]
We show that $Q$ fails on some graph model if it has no real map on $\Omega$. The vertices of this graph are the elements, as boundary vertices, and the words in $\Omega$ that are not the word of an element, as bulk vertices. Each vertex $v$ thus has a word, and we write $d(u,v)$ for the distance between the words of $u$ and $v$. Let $\Phi$ be the set of all functions $\varphi$ from the vertices to the box with $\varphi(i)=\cor(i)$ for every element $i$. It is compact and convex. For nonnegative weights $w=(w_{uv})$ on the pairs of vertices, with total weight $1$, let
\begin{equation*}
F(\varphi,w)=\sum_{\{u,v\}}w_{uv}\big(\|\varphi(u)-\varphi(v)\|_1-d(u,v)\big)\ .
\end{equation*}
For every $\varphi\in\Phi$ some pair satisfies $\|\varphi(u)-\varphi(v)\|_1>d(u,v)$, since otherwise vertices with the same word would have the same value and $\varphi$ would give a real map on $\Omega$. So the maximum of $F(\varphi,w)$ over $w$ is positive for every $\varphi\in\Phi$. As $F$ is continuous and convex in $\varphi$ and linear in $w$, the minimax theorem~\cite{Sion_1958} gives a single $w$ with $F(\varphi,w)>0$ for all $\varphi\in\Phi$.

Let $G$ be the graph model with these vertices and the edge weights $w_{uv}$. For each $r$ choose a minimal $J_r$-cut in $G$, and let $\varphi_r$ be $\beta_r$ on this cut and $0$ elsewhere. The function $\varphi$ with these coordinates belongs to $\Phi$, and an edge leaves the cut exactly if $\varphi_r$ differs at its ends. Hence
\begin{equation*}
0\ <\ F(\varphi,w)\ =\ \sum_r\beta_rS_G(J_r)-\sum_l\alpha_l\sum_{\{u,v\}}w_{uv}[\text{the words of $u$ and $v$ differ in the bit $l$}]\ .
\end{equation*}
For each $l$ the vertices whose word has the bit $l$ equal to $1$ form an $I_l$-cut, and its weight is the inner sum. So the last double sum is at least $\sum_l\alpha_lS_G(I_l)$, and $Q\cdot S_G<0$. The proof applies to inequalities with repeated and trivial terms as well.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:dict}}]
Besides the core bits, the words of $Q(\Dem)$ have one \emph{private} bit for each element $i$, which belongs to the term $S(i)$. We write $(z,0)$ for the word with the core bits $z$ and all private bits $0$, and $(z,i)$ for the word with the core bits $z$ in which the private bit of $i$ is $1$ and the other private bits are $0$. The word of the element $i$ is $\word^i=(x_i,i)$. For two different elements $i$ and $i'$,
\begin{equation}\label{eq:twodist}
d\big((z,0),\word^i\big)=d(z,x_i)+\alpha_i\ ,\qquad d\big(\word^i,\word^{i'}\big)=\alpha_i+\alpha_{i'}+d(x_i,x_{i'})\ .
\end{equation}

\emph{The words of a graph model.} Let $M$ and $M'$ be two sets of vertices of $G$. An edge contributes to the weights of $M\cup M'$ and $M\cap M'$ together at most as often as to those of $M$ and $M'$, so
\begin{equation}\label{eq:submod}
\operatorname{weight}(M\cup M')+\operatorname{weight}(M\cap M')\ \le\ \operatorname{weight}(M)+\operatorname{weight}(M')\ .
\end{equation}
In particular, intersections of minimal cuts for the same set are minimal. For the term $S(i)$ we choose the smallest minimal cut $M_i$, the intersection of all minimal cuts for $\{i\}$, and for the other LHS terms arbitrary minimal cuts. Let $M$ be the cut chosen for a term $I$ other than $S(i)$. If $i\in I$, then $M\cup M_i$ is an $I$-cut and $M\cap M_i$ is a cut for $\{i\}$. By~\eqref{eq:submod} both are minimal, and since $M_i$ is the smallest one, $M_i\subseteq M$. If $i\notin I$, we apply this to the complement of $M$ and find that $M$ and $M_i$ have no vertex in common. Hence every vertex in $M_i$ has the same bits as the boundary vertex of $i$, and its word is $\word^i$. A vertex that lies in no $M_i$ has a word $(z,0)$. The \emph{core words} of $G$ are the $z$ that occur in this way. The boundary vertices have the words $\word^i$, so there are at most as many core words as bulk vertices.

\emph{Functions give maps.} Let $h,k_1,k_2$ be admissible on $X$. Let $\varphi(z,0)$ be the point of the cube with the coordinates $h(z),k_1(z),k_2(z)$ for $z\in X$, and let $\varphi(\word^i)=\cor(i)$. By~\eqref{eq:norm} the contraction condition for two core words is~\eqref{eq:adm}. For a core word $z$ and an element $i$ it reads
\begin{equation*}
\tfrac32m-\lambda_i(z)\ \le\ d(z,x_i)+\tfrac32m-\ell_i\ ,
\end{equation*}
by~\eqref{eq:cornerdist} and~\eqref{eq:twodist}. This is~\eqref{eq:meet}. For two elements it says that their Bell value is nonnegative, by~\eqref{eq:belldist}. Under the hypotheses of~(b) we therefore obtain a real map on the words that occur in $G$, and $Q(\Dem)$ holds on $G$ by Lemma~\ref{lem:estimate}.

\emph{Bell values.} In the situation of~(a) the Bell values need no separate hypothesis. By~\eqref{eq:twodist} the distance of the words of $i$ and $i'$ is $3m-\ell_i-\ell_{i'}+d(x_i,x_{i'})\ge2m$. Two corners have a distance of at most $2m$, unless they are opposite, and then it is $3m$. Hence $\bij i{i'}\ge0$, except possibly if $\lambda_{i'}=-\lambda_i$, and in this case
\begin{equation}\label{eq:bellopp}
\bij i{i'}=d(x_i,x_{i'})-\ell_i-\ell_{i'}\ .
\end{equation}
If the functions meet both demands at the word $x_i$, then $\lambda_i(x_i)\ge\ell_i$ and $-\lambda_i(x_i)\ge\ell_{i'}-d(x_i,x_{i'})$. Adding the two gives $\bij i{i'}\ge0$. So functions as in~(a) give real maps on the words of every graph model, and $Q(\Dem)$ is valid.

\emph{Maps give functions.} Conversely, let $Q(\Dem)$ be valid. By Lemma~\ref{lem:duality} it has a real map on the set of all words $(z,0)$ and $\word^i$. The coordinates $h,k_1,k_2$ of its values at the words $(z,0)$ satisfy~\eqref{eq:adm}, lie in the cube, and meet every demand, because the contraction conditions are equivalent to~\eqref{eq:adm} and~\eqref{eq:meet}.
\end{proof}

\begin{proof}[Proof of Proposition~\textup{\ref{prop:upper}}]
We write the search for a real map as a system of linear inequalities. Let $Q$ have $L$ terms on the LHS and $R$ on the RHS. By Lemmas~\ref{lem:estimate} and~\ref{lem:duality} it is valid if and only if it has a real map on all $2^L$ words. Two words are joined by a path that changes one differing bit at a time, and along it the distances~\eqref{eq:d} add up. So by the triangle inequality it is enough to have~\eqref{eq:contraction} for pairs of words that differ in one bit. For each such pair and each $r$ we introduce a variable that bounds $|\varphi_r(u)-\varphi_r(v)|$ from above, and require that these variables add up to at most $d(u,v)$. The existence of a real map becomes the solvability of a system of linear inequalities with $R\ 2^L+RL\ 2^{L-1}$ variables, a number of inequalities of the same order, and coefficients taken from $Q$. Such a system is solved in a time polynomial in its size, see e.g.~\cite{van_den_Brand_2020}.
\end{proof}

\section{The contraction map of a machine}\label{app:map}

In this appendix we prove Lemma~\ref{lem:rhs}, Theorem~\ref{thm:run}(b) and Theorem~\ref{thm:gates}, for machines with and without gates at once, and supply the functions for Proposition~\ref{prop:ends}. A machine without gates is the case in which all states have type $1$ and there is no type bit. A reader who is interested only in Section~\ref{sec:machines} can skip everything that concerns gates and types.

\subsection{Distances}\label{sec:appdist}

We begin with a bound on the distance between words of different states. We need it for more words than the configurations, since the demands sit at the words $\up a$ and $\lo a$.

The \emph{window} of a state $a$ consists of all control bits, including the type bit, and of the tape bits of the cells that $a$ reads. A \emph{word of the state} $a$ is a core word that has in the window of $a$ the bits of a configuration of $a$. Its other tape bits are arbitrary, so a cell that $a$ does not read may show several symbols or none. The configurations of $a$ and the words $\up a$ and $\lo a$ are examples. For two words $v$ and $u$ of the same state we write $v\le u$, and say that $v$ is \emph{below} $u$, if $u$ has a $1$ wherever $v$ has one.

\begin{lemma}\label{lem:dist}
Let $u$ and $v$ be words of two different states $a$ and $b$ that do not form a gate and its partner. Then
\begin{equation}\label{eq:dist}
d(u,v)\ \ge\ 2g+\big|\ones u-\ones v\big|\ ,
\end{equation}
and if the types of $a$ and $b$ differ, $d(u,v)\ge2g+1+\big|\ones u-\ones v\big|$. If $d(u,v)=2g+\ones u-\ones v$, then $a$ and $b$ are linked, and in every cell that is not read by both states $v$ has ones only where $u$ has ones.
\end{lemma}

\begin{proof}
Let $\Delta$ be the number of bits in which $u$ and $v$ differ among the control bits and the tape bits of the cells read by both states. Let $\Delta'$ be the number of the other tape bits in which they differ. In a cell read by both states, $u$ and $v$ have one $1$ each. Hence $\ones u-\ones v$ is a difference of numbers of ones on the $\Delta'$ other bits, and $|\ones u-\ones v|\le\Delta'$. Equality $\ones u-\ones v=\Delta'$ holds only if $v$ has no $1$ among them.

Let the types of $a$ and $b$ agree. If $a$ and $b$ are linked, then $\Delta=2g$ by the count in~\eqref{eq:movelength}, where the last term comes from the cells that both states read with different symbols. If they are not linked, then $B_a$ and $B_b$ are disjoint. A common bit would come from a link between $a$ or its partner and $b$ or its partner. The two states of this link have the same type, so it would join $a$ to $b$ or the partner of $a$ to the partner of $b$, and links of the second kind are excluded. So $\Delta\ge2(g+1)$.

Let the types differ. If $B_a$ and $B_b$ have common bits, then $a$ is linked to the partner of $b$ or $b$ to the partner of $a$. As a partner has the same control bits and reads the same cells with the same symbols, the count for this link gives the value $2g$ for the bits other than the type bit, and with the type bit $\Delta=2g+1$. If there are no common bits, then $\Delta\ge2(g+1)+1$.

Since $d(u,v)=\Delta+\Delta'$, this proves the two bounds. Equality $d(u,v)=2g+\ones u-\ones v$ requires $\Delta=2g$ and $\Delta'=\ones u-\ones v$, and the last statement follows.
\end{proof}

\subsection{Bell values and right-hand side terms}\label{sec:apprhs}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:rhs}}, with ordinary states in place of states]
\emph{Bell values.} By the proof of Proposition~\ref{prop:dict} only two demands with opposite functions have to be considered, and by~\eqref{eq:bellopp} we have to show that their levels add up to at most the distance of their words. There are four kinds of such pairs.

The first is the upper demand of $a$ and the lower demand of $b$, where $a$ and $b$ have the same type and opposite signs. The levels add up to $2g+\ones{\up a}-\ones{\lo b}\le d(\up a,\lo b)$ by~\eqref{eq:dist}. The second is a start word $s$ and an end word $t$ at states of the same type and opposite signs. The levels add up to $\ones s-\ones t+1-2g\le d(s,t)$. In the other two kinds the states have different types. For the lower demand of $a$ and a start word $s$ the levels add up to $\ones s-\ones{\lo a}+1$. This is at most $d(s,\lo a)$, because the two words also differ in the type bit. For the upper demand of $a$ and the end word $t$ they add up to $\ones{\up a}-\ones t\le d(\up a,t)$.

\emph{RHS terms.} We compare on which sides of the splits certain elements lie, using Table~\ref{tab:corners}. For a state of type $1$ the element of the upper demand belongs to $J_1$ and $J_2$, and that of the lower demand to neither. For a state of type $2$ the element of the upper demand belongs to $J_2$ and not to $J_1$, and that of the lower demand to $J_1$ and not to $J_2$. Hence $J_1$ and $J_2$ separate the two elements of every ordinary state, while $J_3$ separates those of no ordinary state. So $J_3$ is different from $J_1$ and $J_2$. To distinguish $J_1$ from $J_2$ we take a start word at a state $a$ and compare its element with that of the upper demand of $a$. If $a$ has type $1$, the first belongs only to $J_2$ and the second to both, and if $a$ has type $2$, the first belongs to both and the second only to $J_2$. In both cases $J_1$ separates the two elements and $J_2$ does not.

Now consider the LHS term of a core bit. It separates two elements if the bit differs at the words of their demands. A control bit has the same value at $\up a$ and $\lo a$ for every state $a$, and a tape bit separates the two elements of $a$ exactly if $a$ does not read its cell. As every cell is read by some ordinary state, no core bit separates the two elements of every ordinary state, and its term differs from $J_1$ and $J_2$. As some ordinary state reads no cell, every tape bit separates the two elements of this state, and its term differs from $J_3$. For a control bit we compare the start demand with the upper demand of the same state $a$. The control bits agree at the two words, but the functions have opposite signs of $h$, so $J_3$ separates the two elements and the control bit does not.

The remaining LHS terms are single elements. Each side of $J_1$ and $J_2$ contains an element of each ordinary state, and there are at least two such states. Each side of $J_3$ contains the two elements of an ordinary state. So each side has at least two elements.
\end{proof}

\subsection{The functions}\label{sec:appfunctions}

For a core word $z$ and a state $a$ let $z^a$ be the word of $a$ that is obtained from $z$ by overwriting the window of $a$. It is the word of $a$ nearest to $z$, and we write
\begin{equation}\label{eq:mismatch}
\delta_a(z)=d(z,z^a)
\end{equation}
for the number of wrong bits in the window.

\emph{Which words carry the token.} So far only configurations are reached or not, and we have to extend the notion to all words of a state. We say that the token is present at a word $u$ if $k_2$ exceeds the number $\ones u$ by at least $1$. It is then present at all words $v$ below $u$, since $k_2$ changes at most by the distance $\ones u-\ones v$. This suggests that a word should get the token exactly if all configurations below it have it. For a word $v$ of a state we put
\begin{equation}\label{eq:mark}
w(v)=1\ \text{ if all configurations $y\le v$ of this state are reached}\ ,\qquad w(v)=0\ \text{ otherwise}\ .
\end{equation}
For a configuration $v$ this means that $v$ is reached, since no other configuration is below it. A word in which some cell shows no symbol has no configuration below it, so $w(v)=1$. For a word $v$ of a gate or a partner let $v^*$ be the word that differs from $v$ only in the type bit. We call a word $v$ of a gate \emph{closed} if $w(v^*)=0$. All other words of states, among them those of ordinary states, are \emph{open}. For configurations this agrees with Definition~\ref{def:reached}.

In the proofs we use only two properties of the function $w$. We state them separately, because Appendix~\ref{app:delete} uses them for a slightly different function.
\begin{enumerate}[label=\textup{(T\arabic*)}]
\item If $v\le u$ are words of the same state, then $w(v)\ge w(u)$.
\item Let $u$ and $v$ be words of two different states that do not form a gate and its partner. If $u$ is open, $w(u)=1$ and $d(u,v)=2g+\ones u-\ones v$, then $w(v)=1$.
\end{enumerate}
The function~\eqref{eq:mark} has the first property because every configuration below $v$ is also below $u$. For the second let $a$ and $b$ be the states of $u$ and $v$. By Lemma~\ref{lem:dist} they are linked, and in every cell not read by both $v$ has ones only where $u$ has ones. Let $y\le v$ be a configuration of $b$. Let $y'$ be the word that has the control bits of $a$, the symbols of $a$ in the cells read by both states, and the bits of $y$ in all other cells. In these other cells $y'$ has ones only where $u$ has ones. In a cell that only $a$ reads, $u$ has a single $1$, at the symbol of $a$, and $y$ shows a symbol there, so it is the same one. Therefore $y'$ is a configuration of $a$ with $y'\le u$. It is reached because $w(u)=1$. If $a$ is a gate, then $y'^*\le u^*$ is reached as well because $u$ is open, and so $y'$ is open. A move leads from $y'$ to $y$, and $y$ is reached. This holds for every configuration $y\le v$, so $w(v)=1$.

\emph{Where the formulas come from.} Without gates the idea is the following. At every word $v$ of a state $a$ the values $h=\sigma_ag$, $k_1=\ones v$ and $k_2=\ones v+w(v)$ meet the demands with equality. For another word $z$ we look at the nearest word $z^a$ of $a$ and at the number $\delta_a$ of wrong bits. With every wrong bit the height returns by one unit from $\sigma_ag$ towards $0$, and the counters have no room to change. Once the height is $0$, a counter may fall by one unit with every further bit, down to $\ones{z^a}-(\delta_a-g)_+$. Every state thus gives a lower bound for the counters, and we take the largest of these bounds. At a closed word of a gate the upper demand is missing, and as in Figure~\ref{fig:gate}(a) the height and the counters are lowered by $\frac12$. The number $\chi_a$ below switches this on.

\emph{The formulas.} At a given core word only some of the states are used. A state is \emph{visible} at $z$ if it belongs to no pair of a gate and its partner, or if its type agrees with the type bit of $z$. So exactly one member of each pair is visible. For a state $a$ let $w_a(z)=w(z^a)$, let $\chi_a(z)=1$ if $z^a$ is closed and $\chi_a(z)=0$ otherwise, and
\begin{equation}\label{eq:f}
f_a(z)=\ones{z^a}-\max\big(\tfrac12\chi_a\ ,\ \delta_a-g+\chi_a\big)\ ,
\end{equation}
where $\delta_a$ and $\chi_a$ are taken at $z$. For an open word $z^a$ this is $\ones{z^a}-(\delta_a-g)_+$. The functions are
\begin{equation}\label{eq:map}
\begin{split}
&h(z)=\sum_a\sigma_a\big(g-\delta_a-\tfrac12\chi_a\big)_+\ ,\\
&k_\tau(z)=\max\big\{f_a\ (a\text{ of type }\tau)\ ,\ \ f_a+w_a\ (a\text{ of type }\obar\tau)\big\}\qquad(\tau=1,2)\ ,
\end{split}
\end{equation}
where the sum and the maxima run over the states visible at $z$. Without gates they simplify to
\begin{equation}\label{eq:mapone}
\begin{split}
&h=\sum_a\sigma_a(g-\delta_a)_+\ ,\qquad k_1=\max_a\big(\ones{z^a}-(\delta_a-g)_+\big)\ ,\\
&k_2=\max_a\big(\ones{z^a}-(\delta_a-g)_++w_a\big)\ .
\end{split}
\end{equation}

\subsection{Values near a state}\label{sec:appnear}

If the window of a state is wrong in at most $g$ bits, this state determines all three functions, up to an uncertainty at the very border that occurs only for closed words. This is the main step of the proof.

\begin{lemma}\label{lem:near}
Let $z$ be a core word and let $b$ be a state of type $\tau$ that is visible at $z$ with $\delta_b\le g$. Then $\delta_a\ge2g-\delta_b\ge g$ for every other visible state $a$, and so
\begin{equation*}
h=\sigma_b\big(g-\delta_b-\tfrac12\chi_b\big)_+\ .
\end{equation*}
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $z^b$ is open, or if $\delta_b<g$, then $k_\tau=f_b$ and $k_{\obar\tau}=f_b+w_b$ at $z$.
\item If $z^b$ is closed and $\delta_b=g$, then $f_b\le k_\tau\le f_b+1$ and $f_b+w_b\le k_{\obar\tau}\le f_b+w_b+1$ at $z$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $a$ be another visible state. It does not form a pair with $b$. Lemma~\ref{lem:dist} for $z^a$ and $z^b$ and the triangle inequality give
\begin{equation}\label{eq:eps}
\delta_a+\delta_b=2g+\ones{z^a}-\ones{z^b}+\gamma\qquad\text{with }\gamma\ge0\ ,\quad\text{and }\gamma\ge1\text{ if the types differ,}
\end{equation}
and the same with $a$ and $b$ exchanged. So $\delta_a+\delta_b\ge2g$, which proves the statement on $\delta_a$ and on $h$. In particular $\delta_a\ge g$, so the maximum in~\eqref{eq:f} is $\delta_a-g+\chi_a$. Inserting~\eqref{eq:eps} we find
\begin{equation}\label{eq:fa}
f_a=\ones{z^a}-(\delta_a-g)-\chi_a=F-\gamma-\chi_a\ ,\qquad F=\ones{z^b}+(\delta_b-g)\ .
\end{equation}

\emph{The counter $k_\tau$.} A state $a$ of type $\tau$ contributes $f_a\le F$. A state $a$ of type $\obar\tau$ contributes $f_a+w_a\le F-1+1=F$.

\emph{The counter $k_{\obar\tau}$.} A state $a$ of type $\obar\tau$ contributes $f_a\le F-1$. A state $a$ of type $\tau$ contributes $f_a+w_a=F-\gamma-\chi_a+w_a$. This is at most $F$, unless $\gamma=0$, $\chi_a=0$ and $w_a=1$. In this case $z^a$ is open and $w(z^a)=1$. By~\eqref{eq:eps} and the triangle inequality $d(z^a,z^b)\le2g+\ones{z^a}-\ones{z^b}$, and by Lemma~\ref{lem:dist} equality holds. Now~(T2) gives $w_b=1$. So every other state contributes at most $F+w_b$.

\emph{The state $b$ itself} contributes $f_b$ to $k_\tau$ and $f_b+w_b$ to $k_{\obar\tau}$. If $z^b$ is open, $f_b=\ones{z^b}\ge F$. If $z^b$ is closed and $\delta_b<g$, then $f_b=\ones{z^b}-\frac12\ge F$. In both cases $b$ attains the maxima, which is~(i). If $z^b$ is closed and $\delta_b=g$, then $f_b=\ones{z^b}-1$ and $F=\ones{z^b}$, and this gives~(ii).
\end{proof}

\subsection{Changing one bit}\label{sec:appedges}

We now change one bit at a time and show that the functions change slowly enough.

\begin{lemma}\label{lem:edges}
Let $z$ and $z'$ be core words that differ in one bit. Then $|k_1(z)-k_1(z')|\le1$ and $|k_2(z)-k_2(z')|\le1$, and this uses only~\textup{(T1)}. Moreover
\begin{equation*}
|h(z)-h(z')|+\max\big(|k_1(z)-k_1(z')|,|k_2(z)-k_2(z')|\big)\ \le\ 1\ .
\end{equation*}
\end{lemma}

\begin{proof}
\emph{The counters.} We show that the contribution of every state to each of the maxima in~\eqref{eq:map} changes by at most $1$. The two members of a pair count as one here, since one takes over from the other when the type bit changes. There are three kinds of bits for a given state $a$.

If the bit lies in the window of $a$, except for the type bit if $a$ belongs to a pair, then $z^a$ stays the same and $\delta_a$ changes by $1$. By~\eqref{eq:f}, $f_a$ changes by at most $1$, and $w_a$ stays the same.

If the bit is a tape bit outside the window of $a$, let it be $1$ at $z$ and $0$ at $z'$. Then $z'^a\le z^a$, and $\delta_a$ stays the same. Therefore $\ones{z^a}$ falls by $1$ and $w_a$ does not fall, by~(T1). By~(T1) for the partner, a closed word may become open, but not the reverse. If $\chi_a$ stays the same, $f_a$ falls by $1$ and $f_a+w_a$ falls by $1$ or stays the same. If $\chi_a$ falls from $1$ to $0$, the maximum in~\eqref{eq:f} falls by $\frac12$ if $\delta_a<g$ and by $1$ if $\delta_a\ge g$. So $f_a$ falls by $\frac12$ or stays the same, and $f_a+w_a$ changes by at most $1$.

Finally let the bit be the type bit and let $a=\st G$ be a gate of type $\tau$ that is visible at $z$, with its partner visible at $z'$. The windows agree up to the type bit, so $\delta_{\st G^*}(z')=\delta_{\st G}(z)$ and $\ones{z'^{\st G^*}}=\ones{z^{\st G}}$. Let $f^*=f_{\st G^*}(z')=\ones{z^{\st G}}-(\delta_{\st G}-g)_+$. If $z^{\st G}$ is open, then $f_{\st G}=f^*$ and $w_{\st G^*}=1$. The pair contributes $f^*$ and $f^*+1$ to $k_\tau$ at the two words, and $f^*+w_{\st G}$ and $f^*$ to $k_{\obar\tau}$. If $z^{\st G}$ is closed, then $w_{\st G^*}=0$ and $f^*-1\le f_{\st G}\le f^*-\frac12$. The contributions are $f_{\st G}$ and $f^*$ to $k_\tau$, and $f_{\st G}+w_{\st G}$ and $f^*$ to $k_{\obar\tau}$. All differences are at most $1$.

\emph{Bits that change the height.} Let $h(z)\ne h(z')$. We may assume $h(z)\ne0$. By Lemma~\ref{lem:near} there is a single visible state $b$ with $\delta_b(z)\le g-1$, and $h(z)$ is its summand. Let $\tau$ be its type. Again there are three kinds of bits.

(1) The bit lies in the window of $b$, and it is not the type bit if $b$ belongs to a pair. Then $z^b$ is the same at both words, and $\delta_b\le g$ at both. If $z^b$ is open, the height changes by $1$ and the counters do not change, by Lemma~\ref{lem:near}(i) and because $f_b=\ones{z^b}$ at both words. The same holds if $z^b$ is closed and $\delta_b<g$ at both words, with $f_b=\ones{z^b}-\frac12$. If $z^b$ is closed and $\delta_b$ changes from $g-1$ to $g$, then the height changes by $\frac12$. By Lemma~\ref{lem:near}, $k_\tau$ changes from $\ones{z^b}-\frac12$ to a value between $\ones{z^b}-1$ and $\ones{z^b}$, that is, by at most $\frac12$, and the same holds for $k_{\obar\tau}$, with $w_b$ added everywhere.

(2) The bit is a tape bit outside the window of $b$. Then $\delta_b\le g-1$ at both words, and the height can change only if $\chi_b$ does. As above, $\chi_b$ is $1$ at the word at which the bit is $1$, and it is $0$ at the other word. The height changes by $\frac12$. Let $e$ be the number of ones of $z^b$ at the first of these two words, and let $w$ and $w'$ be the values of $w_b$ at the first and the second. By Lemma~\ref{lem:near}(i) $k_\tau$ changes from $e-\frac12$ to $e-1$, and $k_{\obar\tau}$ from $e-\frac12+w$ to $e-1+w'$, where $w\le w'$. Both change by $\frac12$.

(3) The bit is the type bit and $b$ belongs to a pair. At $z'$ the other member of the pair is visible, with the same number of wrong bits, the same sign and the same number $e$ of ones. A word of a partner is never closed, so the height can change only if the word of the gate is closed, and then it changes by $\frac12$. Let now $\tau$ be the type of the gate. By Lemma~\ref{lem:near}(i), $k_\tau=e-\frac12$ and $k_{\obar\tau}=e-\frac12+w_{\st G}$ at the word at which the gate is visible. At the other word $k_{\obar\tau}=e$ and $k_\tau=e+w_{\st G^*}=e$, because the word of the gate is closed. Both counters change by $\frac12$.

In all cases the sum in the lemma is at most $1$.
\end{proof}

\subsection{The demands}\label{sec:appdemands}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:run}(b)} and of Theorem~\textup{\ref{thm:gates}} if the end word is not reached]
Suppose that the end word is not reached. We verify that the functions~\eqref{eq:map} are admissible on $\cube K$ and meet all demands. Then $Q_\Mac$ is valid by Proposition~\ref{prop:dict}(a).

By Lemma~\ref{lem:edges}, \eqref{eq:adm} holds for words that differ in one bit, and by the triangle inequality along a shortest path it holds for all pairs. For the size of the values we have $|h|\le g$ by Lemma~\ref{lem:near}. Further, $f_a\le\ones{z^a}$ and $f_a\ge-\max(\frac12,\delta_a-g+1)\ge-K$. Hence $k_1$ and $k_2$ lie between $-K$ and the number of tape bits plus one, which is at most $K$. Since $m=2K$, we obtain $|h|\le\frac m2$ and $|k_1|+|k_2|\le m$.

Every demand has to be checked only at its own word. This is a word $z$ of a state $a$, which is visible there, with $z^a=z$ and $\delta_a=0<g$. Let $\tau$ be the type of $a$. If $z$ is open, Lemma~\ref{lem:near} gives
\begin{equation*}
\sigma_ah=g\ ,\qquad k_\tau=\ones z\ ,\qquad k_{\obar\tau}=\ones z+w(z)\ .
\end{equation*}
Hence the upper and the lower demand in Table~\ref{tab:demands} hold with equality. At a start word $w(s)=1$ by Definition~\ref{def:reached}, also if $s=\up a$, and the start demand holds with equality. At the end word $w(t)=0$, because $t$ is a configuration that is not reached, and the end demand holds with equality. If $z$ is closed, then $a$ is a gate and has only the lower demand. In this case $\sigma_ah=g-\frac12$ and $k_\tau=\ones z-\frac12$, and the lower demand again holds with equality.
\end{proof}

\emph{The functions for Proposition~\textup{\ref{prop:ends}}.} For machines without gates the proofs of this appendix use only three facts on the function $w$: the properties (T1) and (T2), and $w(s)=1$ and $w(t)=0$ for the start and the end demand. The constant functions $w=0$ and $w=1$ have the two properties. With $w=0$ the functions~\eqref{eq:mapone} are therefore admissible and meet all demands except the start demand. At $s$ they give $k_2-\sigma_ah=\nu-g$, which is the level of the start demand after the coefficient of its element has been raised by $1$. With $w=1$ they meet all demands except the end demand, and at $t$ they give $-k_2-\sigma_ah=-\nu-1-g$, the level of the end demand after its coefficient has been raised by $1$. In both cases the inequality with the raised coefficient is valid by Proposition~\ref{prop:dict}(a).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:gates}} if the end word is reached]
We follow the tokens from the start words to the end word, as in the example of Section~\ref{sec:gateex}.
Suppose that $Q_\Mac$ is valid. Then there are admissible functions on $\cube K$ that meet all demands, by Proposition~\ref{prop:dict}(a). As before~\eqref{eq:pin}, the upper and the lower demand of a state $a$ of type $\tau$ say at every configuration of $a$ that
\begin{equation}\label{eq:pintypes}
k_\tau+\sigma_ah\ \ge\ g+\nu\quad\text{if $a$ is ordinary}\ ,\qquad-k_\tau+\sigma_ah\ \ge\ g-\nu\ .
\end{equation}
We claim that every reached configuration $z$ of a state $a$ of type $\tau$ satisfies
\begin{equation}\label{eq:token}
k_{\obar\tau}-\sigma_ah\ \ge\ \nu+1-g\ ,\qquad\text{and also}\quad\sigma_ah\ge g\quad\text{if $z$ is open.}
\end{equation}
The first inequality says that the token has arrived. We follow the steps by which the reached configurations are obtained, and regard a configuration of a gate as open from the step on at which its partner configuration is obtained.

\emph{Start.} If $z$ is itself a start word, the first inequality is the start demand. If the start word is $\up a$, its demand has the level $\ones{\up a}+1-g$, and it is weaker by the distance $\ones{\up a}-\nu$ at $z$. This is again the first inequality.

\emph{Open configurations.} At an ordinary state we add the two inequalities~\eqref{eq:pintypes} and obtain $\sigma_ah\ge g$. Now let $a$ be a gate and $z^*$ reached. The partner has the type $\obar\tau$ and the same sign, and it is ordinary. By~\eqref{eq:token} for the partner, $k_\tau-\sigma_ah\ge\nu+1-g$ and $\sigma_ah\ge g$ hold at $z^*$. Therefore $k_\tau+\sigma_ah\ge\nu+1+g$ at $z^*$, and $k_\tau+\sigma_ah\ge\nu+g$ at $z$, which is one bit away. This is the missing upper demand. Together with the lower demand in~\eqref{eq:pintypes} it gives $\sigma_ah\ge g$ at $z$.

\emph{Moves.} Let $z$ be reached and open, and let a move lead from $z$ to a configuration $v$ of the state $b$. Then $\sigma_b=-\sigma_a$ and $d(z,v)=2g$, so the function $k_{\obar\tau}+\sigma_ah$ falls by at most $2g$ from $z$ to $v$. At $z$ it is the left side of the first inequality in~\eqref{eq:token} plus $2\sigma_ah\ge2g$. Hence at $v$
\begin{equation*}
k_{\obar\tau}-\sigma_bh\ =\ k_{\obar\tau}+\sigma_ah\ \ge\ (\nu+1-g)+2g-2g\ =\ \nu+1-g\ .
\end{equation*}

So~\eqref{eq:token} holds. Now let the end word $t$ be reached, at an ordinary state $a$ of type $\tau$. Then $k_{\obar\tau}+\sigma_ah\ge\nu+1+g$ at $t$, by adding $2\sigma_ah\ge2g$ to the first inequality of~\eqref{eq:token}. The end demand says $k_{\obar\tau}+\sigma_ah\le\nu+g$. This is a contradiction, and $Q_\Mac$ is false.
\end{proof}

\section{Runs and critical configurations}\label{app:delete}

This appendix contains the proofs of Lemma~\ref{lem:delete} and Proposition~\ref{prop:critical}, the length of the run in Theorem~\ref{thm:size}, and the proof of Corollary~\ref{cor:rays}.

\emph{Proof of Lemma~\textup{\ref{lem:delete}}.} Let $\Mac$ be a machine without gates, with a start word $s$ and an end word $t\ne s$, and let $u$ be a critical configuration of a state $b$. The cases $u=s$ and $u=t$ are included. We keep the functions~\eqref{eq:mapone}, but give the token only to words at which it can arrive without passing through $u$. For a word $v$ of a state we put
\begin{equation}\label{eq:markdel}
\begin{split}
w'(v)=1\quad&\text{if some cell shows no symbol in $v$,}\\
&\text{or if $v$ is a configuration to which a run from $s$ leads that avoids $u$,}
\end{split}
\end{equation}
and $w'(v)=0$ otherwise. Let $h$ and $k_1$ be as in~\eqref{eq:mapone}, and define $k_2$ by~\eqref{eq:mapone} with $w'(z^a)$ in place of $w_a$. Since every run from $s$ to $t$ passes through $u$, we have
\begin{equation}\label{eq:wprime}
w'(u)=0\ ,\qquad w'(t)=0\ ,\qquad w'(s)=1\ \text{ if }u\ne s\ .
\end{equation}

\emph{The two properties.} The function $w'$ has the property~(T1). If $v\le u_0$ and $v\ne u_0$, where $w'(u_0)=1$, then either a cell shows no symbol in $u_0$, and hence none in $v$, or $u_0$ is a configuration, with one $1$ in each cell, and $v$ lacks one of these. The function has the property~(T2) for all words $v\ne u$. Let $u_0$ be a word of a state $a$ with $w'(u_0)=1$, and let $v$ be a word of another state $c$ with $d(u_0,v)=2g+\ones{u_0}-\ones v$. By Lemma~\ref{lem:dist} $a$ and $c$ are linked, and in the cells that are not read by both states $v$ has ones only where $u_0$ has ones. If a cell shows no symbol in $u_0$, then $a$ does not read it, and it shows no symbol in $v$ either. Otherwise $u_0$ is a configuration to which a run leads that avoids $u$. If $v$ agrees with $u_0$ in all cells not read by both states, a move leads from $u_0$ to $v$, and as $v\ne u$ the run to $v$ avoids $u$. If it does not agree, some cell shows no symbol in $v$. In all cases $w'(v)=1$.

\emph{Known values.} We use three facts. First, $h$ and $k_1$ do not depend on $w'$. By Lemma~\ref{lem:edges} for the functions~\eqref{eq:mapone} they satisfy $|h(z)-h(z')|+|k_1(z)-k_1(z')|\le d(z,z')$ on all of $\cube K$, and by Section~\ref{sec:appdemands} they meet the upper and lower demands of all states on $\cube K$. Second, by Lemma~\ref{lem:edges} each counter changes by at most $1$ when one bit changes. Third, the proof of Lemma~\ref{lem:near} uses~(T2) only for the word $v=z^b$ of the state $b$ considered there. So if $a$ is a state with $\delta_a(z)\le g$ and $z^a\ne u$, then
\begin{equation}\label{eq:neara}
h=\sigma_a(g-\delta_a)\ ,\qquad k_1=\ones{z^a}\ ,\qquad k_2=\ones{z^a}+w'(z^a)\ .
\end{equation}
If $z^b=u$ and $\delta_b(z)=g$, then $h=0$ and $k_1=\nu$, and
\begin{equation}\label{eq:nearu}
k_2\in\{\nu,\nu+1\}\ ,
\end{equation}
since the state $b$ contributes $\nu$ and by~\eqref{eq:fa} no other state contributes more than $F+1=\nu+1$. The region of Section~\ref{sec:critical} is
\begin{equation}\label{eq:region}
\Reg_u=\big\{z\in\cube K\colon z^b=u\ ,\ \delta_b(z)<g\big\}\ .
\end{equation}

\emph{Single bits outside the region.} Let $z$ and $z'$ differ in one bit and lie outside $\Reg_u$. If $h(z)=h(z')$, then~\eqref{eq:adm} holds by the second fact. Let $h(z)\ne h(z')$. Then at one of the two words some state $a$ has $\delta_a<g$. The height changes only if $\delta_a$ does, so the bit lies in the window of $a$, and $z^a=z'^a$, with $\delta_a\le g$ at both words. This word is different from $u$, since otherwise one of $z$ and $z'$ would lie in $\Reg_u$. By~\eqref{eq:neara} the counters do not change, and the height changes by $1$.

\emph{Border words.} A \emph{border word} is a word $y\notin\Reg_u$ that differs in one bit from a word in $\Reg_u$. If this bit lies in the window of $b$, then $y^b=u$ and $\delta_b(y)=g$. If it lies outside, then $\delta_b(y)<g$, and $y^b$ differs from $u$ in one tape bit. Either this bit has been raised, so that $y^b$ has $\nu+1$ ones and no cell without a symbol, and $w'(y^b)=0$. Or it has been lowered, so that $y^b$ has $\nu-1$ ones and a cell without a symbol, and $w'(y^b)=1$. By~\eqref{eq:neara}, $k_2(y)=\nu+1$ in the first case and $k_2(y)=\nu$ in the second. Together with~\eqref{eq:nearu} we have at every border word
\begin{equation}\label{eq:border}
h=\sigma_b(g-\delta_b)\ ,\qquad k_1=\ones{y^b}\ ,\qquad k_2\in\{\nu,\nu+1\}\ .
\end{equation}

\emph{All pairs outside the region.} Let $z,z'\notin\Reg_u$, and take a shortest path from $z$ to $z'$ that changes one bit at a time. If it avoids $\Reg_u$, we add up the changes along the path. Otherwise let $y$ be the last word before the path enters $\Reg_u$ for the first time, and $y'$ the first word after it has left $\Reg_u$ for the last time. The parts of the path from $z$ to $y$ and from $y'$ to $z'$ lie outside the region, and the whole path is a shortest one, so it is enough to prove~\eqref{eq:adm} for the border words $y$ and $y'$.

The bits in which $y$ and $y'$ differ are of two kinds. Those in the window of $b$ are at least $|\delta_b(y)-\delta_b(y')|=|h(y)-h(y')|$ in number. Those outside are the bits in which $y^b$ and $y'^b$ differ, and we denote their number by $\delta'$. It remains to show that both counters change by at most $\delta'$, or that a further bit in the window pays for the change.
\begin{itemize}
\item If $\delta'\ge1$, then $k_1$ changes by at most $\delta'$ and $k_2$ by at most $1\le\delta'$.
\item If $\delta'=0$ and $y^b\ne u$, then $y^b=y'^b$, and by~\eqref{eq:neara} both counters are the same at $y$ and $y'$.
\item If $\delta'=0$ and $y^b=u$, then $\delta_b=g$ at both words, so $h=0$ and $k_1=\nu$ at both. The counter $k_2$ changes by at most $1$, and $d(y,y')\ge1$ unless $y=y'$.
\end{itemize}
In all three cases~\eqref{eq:adm} holds for $y$ and $y'$. The values lie in the cube as in Section~\ref{sec:appdemands}. So the functions are admissible on $\cube K\setminus\Reg_u$.

\emph{The demands.} The upper and lower demands are met on $\cube K$ by the first fact. For the start and the end demand we first look at a word $x\in\{s,t\}$ with $x\ne u$. It lies outside $\Reg_u$: if it belongs to $b$, then $x^b=x\ne u$, and if it belongs to another state $a$, then $\delta_a(x)=0$ and hence $\delta_b(x)\ge2g$. So its demand has to be checked only at $x$. By~\eqref{eq:neara} and~\eqref{eq:wprime}, the size of the height there is $g$, and $k_2=\nu+1$ if $x=s$ and $k_2=\nu$ if $x=t$. The demand holds with equality.

Now let $u=s$ or $u=t$. The demand at $u$ has to be met at every $z\notin\Reg_u$, although $u$ itself lies in the region. Take a shortest path from $z$ to $u$, and let $y$ be the last word before it first enters $\Reg_u$. Then $d(z,u)=d(z,y)+d(y,u)$, and since the functions are admissible, the function of the demand changes by at most $d(z,y)$ between $z$ and $y$. So it is enough to check the demand at the border word $y$, where $d(y,u)\ge1$. By~\eqref{eq:border} we have $\sigma_bh=g-\delta_b(y)\le g$ and $\nu\le k_2\le\nu+1$, hence
\begin{equation*}
\begin{split}
&\phantom{-}k_2-\sigma_bh\ \ge\ \nu-g\ \ge\ (\nu+1-g)-d(y,u)\ ,\\
&-k_2-\sigma_bh\ \ge\ -\nu-1-g\ \ge\ (-\nu-g)-d(y,u)\ .
\end{split}
\end{equation*}
The first line is the start demand at $y$ if $u=s$, and the second is the end demand if $u=t$. This proves Lemma~\ref{lem:delete}.\hfill$\square$

\begin{proof}[Proof of Proposition~\textup{\ref{prop:critical}}]
We first show that the regions of two critical configurations $u\ne v$ are disjoint, so that one core word cannot serve two of them. Let $z$ lie in both. If $u$ and $v$ belong to the same state, they agree with $z$ in the cells that the state does not read, and with each other in all other bits, so $u=v$. If they belong to different states, their distance is at least $2g$ by~\eqref{eq:control} (Lemma~\ref{lem:dist}). But $z$ differs from each of them in fewer than $g$ bits, a contradiction.

A graph model $G$ with fewer than $p$ bulk vertices has fewer than $p$ core words, so one of the $p$ regions $\Reg_u$ contains none of them. The Bell values of $Q_\Mac$ are nonnegative by Lemma~\ref{lem:rhs}. By Lemma~\ref{lem:delete} and Proposition~\ref{prop:dict}(b), $Q_\Mac$ holds on $G$.
\end{proof}

\emph{The length of the run in Theorem~\textup{\ref{thm:size}}.} The run changes the tape along $\Gamma_n$, in $2^n-1$ steps of three moves each, and we have to count the additional moves between the hubs. A step up, which changes a cell from $0$ to $1$, leads from $\st H$ to $\st H'$, and a step down leads from $\st H'$ to $\st H$. Between two steps the machine is at a hub, and it needs one additional move between the hubs if the two steps have the same direction, both up or both down. The first cell can always be changed, and $0\cdots0$ allows no other change. So along the path the steps with odd numbers change the first cell, and these are alternately up and down. For $n\ge2$ each of the $2^{n-1}-1$ steps with an even number lies between an up and a down step, and has the same direction as exactly one of them. This gives $2^{n-1}-1$ additional moves. The first step is up and starts at $\st H$, while the start word is at $\st H'$, which gives one more. The last step is the $2^{n-1}$th step that changes the first cell. It is down and ends at $\st H$, while the end word is at $\st H'$, and this gives another one. The number of configurations is one more than the number of moves,
\begin{equation*}
3(2^n-1)+(2^{n-1}-1)+2+1=7\cdot2^{n-1}-1=q_n\ .
\end{equation*}
For $n=1$ the run is that of Figure~\ref{fig:run}, with $q_1=5$ configurations.

\begin{proof}[Proof of Corollary~\textup{\ref{cor:rays}}]
Add $N-4n-5$ parties that occur in no term of $Q_n$. The value of $Q_n$ on a graph model for $N$ parties does not change if the boundary vertices of the added parties are merged with that of the purifier, and this keeps the number of bulk vertices. Hence $Q_n$ is nonnegative on the entropies of all graph models with fewer than $q_n$ bulk vertices, and hence on the cone that they generate. It is also false for $N$ parties, as one sees by adding boundary vertices without edges to a violating graph. The cone $\HEC_N$ is polyhedral, and its vectors have nonnegative entries, so it is generated by its extreme rays. Therefore $Q_n$ is negative on some extreme ray. This ray is not in the cone generated by the small graph models, and a graph model that realizes a vector on it violates $Q_n$ and has at least $q_n$ bulk vertices. Finally $q_1=5\ge2^2$ and $q_n=7\cdot2^{n-1}-1\ge2^{n+1}$ for $n\ge2$, and $n+1\ge(N-4)/4$.
\end{proof}

\section{Proofs for rule systems}\label{app:rules}

\begin{proof}[Proof of Lemma~\textup{\ref{lem:rules}}]
By the theorem on alternating machines quoted in Section~\ref{sec:rules} it is enough to translate the computation of an alternating machine that uses a polynomial number $\nu$ of cells. We may assume that the head never leaves these cells, by rejecting when it would leave. We may also assume that only snapshots in an accepting or a rejecting state have no successor, since any other one without successors can be led to such a state. Finally we may assume that no snapshot has more than two successors, by splitting a choice into several.

Write a snapshot as a tape of $\nu$ symbols, where the symbol of a cell is the letter on the tape of the Turing machine, or a pair of this letter and the state if the head is there. A step changes at most two neighboring cells. For each position of the head and each content of this cell and its neighbors, let $P$ be the block of these cells. An accepting state gives the rule with $P$ alone, and a rejecting state gives no rule. An existential state gives one rule with $P$ and $P_1$ for each possible step, where $P_1$ is the content of the same cells after the step. A universal state gives a single rule with $P$ and the contents after all its possible steps. The number of rules is polynomial in $\nu$. A snapshot is accepted by this rule system exactly if the alternating machine accepts from it, since both sets are the smallest ones with the same property.
\end{proof}

\emph{The machine of a rule system.} Let $\sigma_1=+1$ be the sign of $\st H_1$ and $\sigma_2=-1$ that of $\st H_2$. For each rule and each type $\tau$ the machine has the following states.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For a rule with the block $P$ alone there is a state $\st E$ of type $\tau$ and sign $-\sigma_\tau$ that reads $P$ and is linked to $\st H_\tau$.
\item For a rule with further blocks there is a chain of linked states of type $\tau$. It is $\st E,\st G_1,\st H_\tau$ if there is one further block and $\st E,\st G_1,\st D,\st G_2,\st H_\tau$ if there are two. The states $\st E$ and $\st D$ read nothing and have the sign $\sigma_\tau$. The gates $\st G_i$ read $P$ and have the sign $-\sigma_\tau$.
\item For each further block $P_i$ there are the partner $\st G_i^*$ of $\st G_i$, of type $\obar\tau$, and a state $\st A_i$ of type $\obar\tau$ and sign $\sigma_\tau$ that reads $P_i$. The state $\st A_i$ is linked to $\st G_i^*$ and to the hub $\st H_{\obar\tau}$. The move from $\st A_i$ to $\st G_i^*$ rewrites $P_i$ to $P$.
\end{enumerate}
Every rule and every type has its own states $\st E,\st D,\st G_i,\st G_i^*,\st A_i$. The start words are the words $\up{\st E}$ of all states $\st E$, so that every configuration of every $\st E$ is reached. The end word is the configuration of $\st H_1$ with the tape $y_0$. The signs of linked states are opposite because $\sigma_{\obar\tau}=-\sigma_\tau$, and no link joins members of two pairs, so this is a machine with gates.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:reduction}}]
We write $(a,y)$ for the configuration of the state $a$ with the tape $y$.

\emph{If $y$ is accepted, then $(\st H_\tau,y)$ is reached for both types.} The accepted tapes are obtained one after another, and we may assume the statement for the tapes $y[P_i]$ of the rule by which $y$ is accepted. If the rule has the block $P$ alone, $(\st E,y)$ is reached and moves to $\st H_\tau$. Otherwise each $(\st H_{\obar\tau},y[P_i])$ is reached. It moves to $\st A_i$, and the move from there to $\st G_i^*$ changes the tape to $y$. So $(\st G_i^*,y)$ is reached, and $(\st G_i,y)$ is open. The configuration $(\st E,y)$ is reached and moves along the chain through the open gates to $\st H_\tau$.

\emph{If a hub is reached with the tape $y$, then $y$ is accepted.} Since moves can be reversed, a run need not follow the chains from $\st E$ to the hub, and we have to control all configurations that it can visit. We show a stronger statement. Every reached configuration $(a,y)$ has the property that Table~\ref{tab:invariant} states for its state $a$, provided it is open. As before we follow the steps by which the reached configurations are obtained, and a gate is open from the step on at which its partner is reached with the same tape.

\begin{table}[ht]
\centering
\begin{tabular}{|l|l|}
\hline
state & property of the tape $y$\\
\hline\hline
hub, $\st A_i$, and the last gate of a chain & $y$ is accepted\\
$\st E$ for a rule with the block $P$ alone & $y$ is accepted\\
$\st G_i^*$ & $y$ matches $P$, and $y[P_i]$ is accepted\\
$\st D$, and $\st G_1$ in a chain with two gates & $y$ is accepted, or $y[P_1]$ is accepted\\
$\st E$ for a rule with further blocks & none\\
\hline
\end{tabular}
\tabcap
\caption{What is known about the tape when a state is reached and open.}\label{tab:invariant}
\end{table}

The start words have the property, since a tape that matches $P$ is accepted by a rule with $P$ alone. We check that every move, in either direction, leads to a configuration with the property if it starts from one.

\emph{Moves between a hub and a state $\st A_i$ or $\st E$.} They keep the tape, and the properties at both ends are the same. For $\st E$ this concerns the rules with $P$ alone.

\emph{Moves between $\st A_i$ and $\st G_i^*$.} If the tapes are $y'$ at $\st A_i$ and $y$ at $\st G_i^*$, then $y$ matches $P$ and $y'=y[P_i]$. So the two properties say the same.

\emph{Gates.} A reached configuration $(\st G_i,y)$ is open only if $(\st G_i^*,y)$ has been reached, so $y$ matches $P$ and $y[P_i]$ is accepted. For $\st G_1$ in a chain with two gates this is the property. In a chain with one gate the rule accepts $y$. At $\st G_2$ the move came from $\st H_\tau$, where $y$ is accepted, or from $\st D$. In the latter case $y$ is accepted, or $y[P_1]$ is. In the second of these cases $y[P_2]$ is accepted as well, because the gate is open, and the rule accepts $y$.

\emph{Moves away from an open gate.} They keep the tape. For a move to $\st E$ there is nothing to show, a move from a last gate leads to a hub or to $\st D$ with an accepted tape, and a move from $\st G_1$ to $\st D$ keeps the property.
\end{proof}

\emph{The remaining steps in the proof of Theorem~\textup{\ref{thm:exptime}}.} The machine has at most $8$ states for each rule and each type, besides the two hubs. The number $K$ of core bits is at most polynomial in the numbers of states, links, cells and symbols, and so are the levels and $m=2K$. So the list of terms, with unary coefficients, is computed in polynomial time. The hypotheses of Lemma~\ref{lem:rhs} are satisfied for ordinary states. We may assume that every cell occurs in a rule, since other cells never matter, and that there is at least one rule, since a rule with $P_1=P$ accepts nothing and can be added. Every cell is then read by the ordinary state $\st A_1$ or $\st E$ of a rule, and the hubs are ordinary states of opposite signs that read nothing. Hence the RHS consists of three different terms, and none of them cancels against the LHS.

\begin{proof}[Proof of Corollary~\textup{\ref{cor:time}}]
By the time hierarchy theorem~\cite{Hartmanis_1965} (see e.g.~\cite{Allender_1998}) some problem is decided in time $O(8^L)$ but not in time $O(2^L)$, where $L$ is the length of the input. By~\cite{Chandra_1981} an alternating machine with a memory of $O(L)$ cells decides it. The rule system of this machine, constructed in the proof of Lemma~\ref{lem:rules}, has $O(L)$ cells with fixed alphabets, and a bounded number of rules for each position of the head. A rule gives a bounded number of elements. So there is a constant $C$ with $N\le C(L+1)$. Conversely, the system has at least $L$ cells, and each rule concerns at most three of them. We may assume that every cell occurs in a rule, by adding for each cell a rule with $P_1=P$ on this cell, which accepts nothing. The bound on $N$ then holds with a larger $C$, and $L=O(N)$. A hub has $O(N)$ links, and we can take $g=O(N)$, so that $K=O(N^2)$. The numbers of terms and the coefficients are therefore bounded by a polynomial $\pi(N)$, and the list is computed in a time polynomial in $L$. If validity were decided in time $O(2^{cN})$ for such lists with $c<1/C$, the problem would be decided in time $O(2^L)$, a contradiction.
\end{proof}

\section{Triples}\label{app:sb}

In this appendix we prove Lemma~\ref{lem:triples}, the two statements on $\trp Q_\Mac$ that are used in the proof of Theorem~\ref{thm:main}(b), and Corollary~\ref{thm:sb}.

\begin{proof}[Proof of Lemma~\textup{\ref{lem:triples}}]
We write $I'$ and $J_r'$ for the sets that replace $I$ and $J_r$.

(a) Let $Q$ fail on $G$. We build $G'$ by turning the boundary vertex of $i$ into a bulk vertex $v$ and joining it to the boundary vertices of $i_1,i_2,i_3$ by edges of a weight $\theta$ that is at least as large as all $S_G(J_r)$. A minimal cut for an LHS term $I$ in $G$, together with the triple if $v$ belongs to it, is an $I'$-cut in $G'$ of the same weight, so $S_{G'}(I')\le S_G(I)$. Also $S_{G'}(i_r)\le\theta$. Now take a $J_r'$-cut in $G'$. If $v$ is on the side of $i_r$ in this cut, then the edges from $v$ to the other two elements are cut, and the weight is at least $2\theta\ge S_G(J_r)+\theta$. If $v$ is on the other side, the edge from $v$ to $i_r$ is cut, and the rest is a $J_r$-cut in $G$. The weight is again at least $S_G(J_r)+\theta$. Hence
\begin{equation*}
Q'\cdot S_{G'}\ \le\ Q\cdot S_G+3m\theta-3m\theta\ <\ 0\ .
\end{equation*}

(b) Let $G'$ be a graph model for the elements of $Q'$ with fewer than $p$ bulk vertices. Let $T$ be a minimal cut for $\{i_1,i_2,i_3\}$, and let $G$ be the graph model in which all vertices of $T$ are merged into one, the boundary vertex of $i$. It has no more bulk vertices than $G'$, so $Q$ holds on it. We compare the terms.

Let $M$ be a minimal $I'$-cut in $G'$ for an LHS term with $i\in I$. Then $M\cup T$ is an $I'$-cut, and $M\cap T$ is a cut for the triple, whose weight is at least that of $T$. By~\eqref{eq:submod} the weight of $M\cup T$ is at most that of $M$. As $M\cup T$ contains $T$, it is also an $I$-cut of $G$, and $S_G(I)\le S_{G'}(I')$. For $i\notin I$ the same follows by passing to complements.

For the RHS let $M$ be a minimal $J_r$-cut in $G$, regarded as a set of vertices of $G'$ that contains all of $T$ or nothing of it. Let $M_r$ be a minimal cut for $\{i_r\}$ in $G'$. The set of vertices that lie in exactly one of $M$ and $M_r$ is a $J_r'$-cut, because $i_r$ has changed the side and no other element has. An edge that leaves this set leaves $M$ or $M_r$, so $S_{G'}(J_r')\le S_G(J_r)+S_{G'}(i_r)$. We add up the terms of $Q'$. The three terms $mS_{G'}(i_r)$ on the LHS cancel against those from the RHS, and
\begin{equation*}
Q'\cdot S_{G'}\ \ge\ Q\cdot S_G\ \ge\ 0\ .\qedhere
\end{equation*}
\end{proof}

\emph{The RHS terms.} At least one triple occurs for each shape. For the first shape the positive hub $\st H$ or $\st H_1$ has the function $k_1+h$, with the corner $(m,m,m)$. For the second shape the start demand of $\Mac_n$ has the function $k_2+h$, with the corner $(0,m,m)$, and the hub $\st H_2$ of a rule system has the function $-k_2-h$, with the corner $(m,0,0)$. On a triple $i_1,i_2,i_3$ the split $J_r$ separates $i_r$ from the other two, so the three splits are different from each other. An LHS term separates the members of a triple only if it is a single element. Each side of each $J_r$ has at least two elements in $Q_\Mac$, as is shown in the proof of Lemma~\ref{lem:rhs}, and replacing an element by a triple adds one element to each side. So no $J_r$ is a term on the LHS, and the RHS consists of three terms.

\emph{The number of parties.} We count the elements of $\trp Q_{\Mac_n}$ with Table~\ref{tab:corners}. The machine has $n+1$ positive states, with the functions $\pm k_1+h$, and $n+1$ negative states, with $\pm k_1-h$. The start and the end demand, at the negative state $\st H'$, have the functions $\pm k_2+h$. For the first shape the $2n+2$ demands of the positive states become triples, and the other $2n+4$ elements remain single. Together these are $3(2n+2)+2n+4=8n+10$ elements, one of which is the purifier. For the second shape only the start demand is replaced, and we obtain $4n+8$ elements.

\emph{Superbalanced inequalities.} To prove Corollary~\ref{thm:sb} we have to remove the Bell values of $\trp Q_\Mac$ without losing the bound on the number of bulk vertices. The mutual information $\MI i{i'}=S(i)+S(i')-S(ii')$ of two elements takes the value $2$ on their Bell pair and vanishes on every other Bell pair. The \emph{superbalanced part} of an inequality $Q$ is
\begin{equation}\label{eq:sb}
\sbp Q=Q-\frac12\sum_{\{i,i'\}}\bij i{i'}\MI i{i'}\ ,
\end{equation}
where the sum runs over all pairs of elements and equal terms are collected. All its Bell values are zero. If the Bell values of $Q$ are nonnegative and $Q$ fails on a graph model, then $\sbp Q$ fails on it too, since mutual informations are nonnegative by subadditivity. The converse can go wrong: there are valid inequalities with a false superbalanced part~\cite{Ju:2026lyu,Canli_2026}. But it holds under a condition on the RHS. We write $\MI i{i'}_G$ for the value of the mutual information on $G$.

\begin{lemma}[{special case of~\cite[Theorem~3]{Canli_2026}}]\label{lem:extract}
Let $G$ be a graph model for at least two parties, let $i$ and $i'$ be two elements, and let $\mathcal J$ be a family of subsets of $\V$ of which at most two separate $i$ from $i'$, apart from single elements and their complements. Then the edge weights of $G$ can be lowered so that the resulting graph model $G'$ satisfies
\begin{equation}\label{eq:extract}
S_{G'}(X)\ \le\ S_G(X)-\tfrac12\MI i{i'}_G[X\text{ separates }i,i']
\end{equation}
for all nonempty proper subsets $X$ of $\V$, with equality for all $X\in\mathcal J$.
\end{lemma}

In the cited theorem the sets that separate $i$ from $i'$, each named by the part that contains $i$, form two chains under inclusion. Two sets are always two chains, the sets $\{i\}$ and $\V\setminus\{i'\}$ can be added to them, and all other entropies in $\mathcal J$ stay the same. For valid inequalities the following proposition is a case of~\cite[Corollary~10]{Canli_2026}, applied to one pair of elements after another.

\begin{proposition}\label{prop:sb}
Let any two elements with a nonzero Bell value be separated by at most two RHS terms of $Q$, and let $p\ge1$. If $Q$ holds on every graph model with fewer than $p$ bulk vertices, then so does $\sbp Q$.
\end{proposition}

\begin{proof}
The Bell values of $Q$ are nonnegative, because Bell pairs have no bulk vertices. We subtract the terms of~\eqref{eq:sb} one after the other. Suppose that some of the pairs have been treated, that the inequality $Q'$ obtained so far holds on every graph model with fewer than $p$ bulk vertices, and that $i,i'$ is the next pair with $\bij i{i'}>0$. The Bell value of $Q'$ at this pair is still $\bij i{i'}$, since the mutual informations of other pairs vanish on the Bell pair of $i$ and $i'$. We write $Q'$ with all terms on the left. The terms with a negative coefficient are RHS terms of $Q$ or single elements. So the family $\mathcal J$ of these terms satisfies the hypothesis of Lemma~\ref{lem:extract}.

Let $G$ have fewer than $p$ bulk vertices, and let $G'$ be the graph model of the lemma. It has the same vertices, so $Q'$ holds on it. When we pass from $G$ to $G'$, the entropies of the terms that separate $i$ from $i'$ fall by at least $\frac12\MI i{i'}_G$, and by exactly this amount if the coefficient is negative. The entropies of the other terms stay the same if the coefficient is negative, and they do not grow if it is positive. Hence
\begin{equation*}
0\ \le\ Q'\cdot S_{G'}\ \le\ Q'\cdot S_G-\tfrac12\MI i{i'}_G\bij i{i'}\ .
\end{equation*}
This says that $Q'-\frac12\bij i{i'}\MI i{i'}$ holds on $G$. After all pairs have been treated we have $\sbp Q$.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{thm:sb}}]
Let $\Mac$ be the machine $\Mac_n$ or the machine of a rule system, and let $Q=\trp Q_\Mac$ be the inequality constructed in Section~\ref{sec:pattern} for the first shape. The corners of all its elements have an even number of coordinates $m$, so any two of them differ in at most two coordinates, and Proposition~\ref{prop:sb} applies to $Q$. By Lemma~\ref{lem:rhs} the Bell values of $Q_\Mac$ are nonnegative, whether $Q_\Mac$ is valid or not. This says that $Q_\Mac$ holds on all graph models without bulk vertices, since these are sums of Bell pairs. By Lemma~\ref{lem:triples}(b) with $p=1$, applied to one element after another, the same is true of $Q$, so its Bell values are nonnegative as well.

(a) By the proof of Theorem~\ref{thm:main}(b), $Q=\trp Q_{\Mac_n}$ has $8n+9$ parties, is false, and holds on every graph model with fewer than $7\cdot2^{n-1}-1$ bulk vertices. By Proposition~\ref{prop:sb} and the remark after~\eqref{eq:sb} both statements pass to $\sbp Q$.

(b) The upper bound is Proposition~\ref{prop:upper}. For the hardness we translate a rule system and a tape $y_0$ into $2\sbp Q$, which has integer coefficients and is computed in polynomial time, since $\sbp Q$ has at most one term more than $Q$ for each pair of elements and for each element. If $y_0$ is not accepted, then $Q$ is valid, and so is $\sbp Q$ by Proposition~\ref{prop:sb} for all $p$. If $y_0$ is accepted, then $Q$ and $\sbp Q$ are false.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}